\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,headheight=15pt,headsep=17pt,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,xcolor,fancyhdr}
\definecolor{ink}{RGB}{19,68,87}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={Preliminary project\textemdash posted by Scott Mutchnik},pdftitle={Stable forking in finite rank}]{hyperref}
\usepackage{booktabs,needspace,enumitem}
\setlist{topsep=3pt,itemsep=2pt,parsep=1pt}
\newcommand{\partnamehere}{Introduction}
\newcommand{\division}[3]{\clearpage\renewcommand{\partnamehere}{#2}\phantomsection\label{#3}\pdfbookmark[0]{#2}{#3book}
\noindent{\small\color{ink}\sffamily PART #1}\par\smallskip
\noindent{\LARGE\bfseries\color{ink}#2}\par\medskip}
\newcommand{\head}[1]{\par\Needspace{6\baselineskip}\medskip\noindent{\color{ink}\large\bfseries #1}\par\nobreak\smallskip}
\newcommand{\subhead}[1]{\par\Needspace{4\baselineskip}\smallskip\noindent{\color{ink}\bfseries #1}\par\nobreak}
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prp}[thm]{Proposition}
\newcommand{\st}{\mathrel{\leq_{\rm s}}}
\newcommand{\wk}{\mathrel{\leq_{\rm w}}}
\newcommand{\hull}[1]{\langle #1\rangle}
\newcommand{\ind}{\mathrel{\perp\!\!\!\perp}}
\newcommand{\dep}{\mathrel{\not\!\perp\!\!\!\perp}}
\newcommand{\K}{\mathcal K}

\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\acl}{acl}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\tp}{tp}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Introduction and main results}{intro}
\begin{center}
{\LARGE\bfseries Stable forking in finite rank\par}
\vspace{9pt}
{\large\renewcommand{\thefootnote}{\fnsymbol{footnote}}%
Preliminary project---posted by Scott Mutchnik\footnote{Scott Mutchnik was supported by a grant of access under OpenAI's support for academic researchers, as well as by the NSF under Grant No.~DMS-2303034.}\par}
\setcounter{footnote}{0}
\smallskip
{\small University of Illinois Chicago\quad
\href{mailto:mutchnik@uic.edu}{\texttt{mutchnik@uic.edu}}\par}
\smallskip
{\small January 2, 2027\par}
\medskip
\begin{minipage}{.94\linewidth}
\small\raggedright\textbf{\textcolor{ink}{AI statement.}} The text of this manuscript and the results are entirely AI-generated using \mbox{ChatGPT 6.3 Astra}, and have not yet been verified by a human. I intend to develop the human understanding of these results in future work, and welcome potential collaborators.
\end{minipage}
\end{center}
\begin{abstract}
For finite-rank supersimple theories we determine the pairs of positive SU-ranks at which forking must have a stable witness. With the base fixed when testing stability, the universal range is $\min(m,n)\le2$, with one further pair, $(3,3)$, under countable categoricity. When the base parameters vary on the parameter side of the formula, the range is $m\le2$ in both classes. For stability of the forking relation itself, the fixed-base range is $\min(m,n)\le2$ or $(3,3)$ in both classes, and the varying-base range is $m\le2$ in both. The distinction at $(3,3)$ comes from a sequence of forking types converging to an independent type. We prove a rank-invariance theorem and give two predimension constructions. One countably categorical theory supplies the counterexamples at $(3,4)$ over the empty set and $(3,1)$ over a singleton.
\end{abstract}

\head{Introduction}
Forking in a simple theory gives a notion of dependence with much of the formal behavior of algebraic dependence in a field. Can one always detect a particular dependence by a formula that cannot order an infinite sequence? In the stable forking question of Hart, Kim and Pillay the formula may depend on the particular pair \cite{Kim,AKP,FM}. Freitag and Mutchnik \cite[Theorem 1.3, Remark 4.6 and Question 4.7]{FM} gave a supersimple counterexample using ChatGPT~5.6, and asked what happens in finite rank, in particular for two types of rank three, and under countable categoricity. The AI paper \cite{AI} subsequently gave a countably categorical example at ranks $(101,101)$. We determine the exact thresholds, including the rank-three case.

Work in a monster model of a complete supersimple theory $T$. Write $r$ for SU-rank, $a\ind_C b$ for nonforking and $a\dep_C b$ for forking. Throughout, finite rank means that each finite tuple has finite SU-rank. Take finite tuples $a,b$ and a small set $C$, with
\[
                         m=r(a/C),\qquad n=r(b/C).
\]
If $a\dep_C b$, a \emph{witness} consists of a parameter-free formula $\varphi(x;y,z)$ and a finite tuple $c$ from $C$ such that $\varphi(a;b,c)$ holds and $\varphi(x;b,c)$ forks over $C$. Variables may be repeated or unused. Stability refers to the partition at the semicolon.
\begin{itemize}
\item A \emph{based} witness requires stability of $\varphi(x;y,c)$ in the language with $c$ named.
\item An \emph{ordinary} (non-based) witness requires stability of $\varphi(x;y,z)$, with $y,z$ varying together.
\end{itemize}
The two witness questions agree over $\varnothing$. Ordinary stable forking here uses the whole parameter set $Cb$ for an extension over $C$. This differs from the strong stable forking of \cite[Definition 2.1]{AKP}, which allows the base to lie outside the parameter set.

\head{The four questions}
A formula $\theta(x;y)$ is stable if there are no sequences $(u_i,v_i)_{i<\omega}$ with $\theta(u_i;v_j)$ exactly when $i>j$. For the forking relation, which need not be definable, we use indiscernible sequences, following \cite[\S4]{PW}, \cite[Remarks 7.5--7.6]{BFM} and \cite[\S2, Conjecture 3]{Mut}. We call the witness questions \emph{local} and the questions about the relation \emph{global}. Failure of the global assertion at $(m,n)$ means one of the following, as appropriate.
\begin{enumerate}[label=(\roman*)]
\item With a fixed base $C$, a $C$-indiscernible sequence $(a_i,b_i)_{i<\omega}$ has $r(a_i/C)=m$, $r(b_i/C)=n$ and $a_i\dep_C b_j$ exactly when $i>j$, for $i\ne j$.
\item With a varying base, an indiscernible sequence $(a_i,b_i,c_i)_{i<\omega}$, with $c_i$ enumerating $C_i$, satisfies, for $i\ne j$,
\[
 r(a_i/C_j)=m,\qquad r(b_j/C_j)=n,\qquad
             a_i\dep_{C_j} b_j\quad\Longleftrightarrow\quad i>j.
\]
\end{enumerate}
The bases may be infinite. The diagonal is immaterial, since interleaving two disjoint subsequences makes the diagonal have either prescribed direction. The rank conditions apply in both directions. Equivalently one can rule out such patterns on sufficiently long arbitrary sequences by Erd\H{o}s--Rado extraction, since the requirements depend only on the complete pair types. In Part IV we explain why conjoining a rank test to the relation would give a different question.

\begin{mainthm}\label{main}
For positive integers $m,n$, the following are exactly the ranges in which the indicated assertion holds for every theory of the specified class and every small base. Both columns concern finite-rank supersimple theories. The second has no categoricity assumption.
\end{mainthm}
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lll@{}}
\toprule
Assertion & Countably categorical & General\\
\midrule
Based stable witnesses & $\min(m,n)\le2$ or $(3,3)$ & $\min(m,n)\le2$\\
Ordinary stable witnesses & $m\le2$ & $m\le2$\\
\addlinespace
Fixed-base relation & $\min(m,n)\le2$ or $(3,3)$ & $\min(m,n)\le2$ or $(3,3)$\\
Varying-base relation & $m\le2$ & $m\le2$\\
\bottomrule
\end{tabular}
\end{center}
In both columns $m$ is the rank of the object tuple, and $(3,3)$ denotes the additional ordered pair $(m,n)=(3,3)$. Zero ranks are vacuous. Replacing exact ranks by upper bounds gives the same table. The examples at $(3,1)$, $(3,3)$ and $(3,4)$ use real singletons in finite many-sorted languages. In particular the general based obstruction occurs at joint rank five over the empty set.

\subhead{What separates the two questions at rank three}
On two fixed marginal types of rank three the joint rank cannot change between the two directions of an indiscernible sequence. With finitely many orbits over the base this gives a stable formula defining the forking locus. Without that finiteness, consider a sequence of joint types
\[
             p_0,\ q_0,\ p_1,\ q_1,\ p_2,\ \ldots
\]
such that every two consecutive types occur as the two colors of an arbitrary bipartite graph. Any stable formula takes the same value on all these types. If the $p_i$ converge to a type $p_\infty$, it takes that value also at $p_\infty$. We construct this situation with all finite terms of rank five and the limit of rank six. Thus no one of the steps is a change from forking to independence. The limit alone makes that change.

\begingroup\setlength{\parskip}{2pt}\pdfbookmark[1]{Previous work and the arguments here}{Lit}\head{Previous work and the arguments here}
\subhead{Low ranks and the position of the base}
Peretz \cite[Theorem 2]{Peretz} proved the $(2,2)$ result in the countably categorical supersimple setting, including stability of the fixed-base relation. Brower \cite[Theorem 2.3.4]{Brower} proved the empty-base case $(2,n)$ for all finite $n$ without categoricity. Naming constants gives the based statement. For this thesis reference see \cite[\S1]{AI} and \cite[\S3, discussion following Observation 1]{Mut}. The directly comparable statements in Brower and Hill \cite[Theorems 3.15 and 3.17]{BH} concern the empty base and relative stability, respectively, under dependence witnessed by imaginaries. Supersimplicity suffices for their hypothesis by \cite[Corollary 5.9]{BPW} and \cite[Corollary 1.6]{BH}. Transposition with the base fixed gives the other orientation. For CM-trivial supersimple theories, Palac\'in and Wagner \cite[Theorem 4.1 and Corollary 4.4]{PW} proved stability of the independence relation, even allowing the base to vary, and deduced stable forking in the countably categorical supersimple case. Their result has no rank restriction.

The ordinary case $m=1$ follows immediately from algebraicity, as in the first step of \cite[Proposition 3.12]{BH}. Theorem~\ref{rankone} below gives an ordinary witness whenever $r(a/Cb)\le1$. We use a canonical base in the parameter position and a formula excluding a finite complete bipartite graph. This is closely related to Brower's quasidesign argument \cite[Proposition 2.2.2]{Brower}, \cite[Propositions 3.7--3.8]{BH}, as described in \cite[Remark 7.23]{BFM}. The additional point is to retain stability as the base moves, including at $(2,2)$. We remove the finitely many exceptional solutions algebraic over $C$ by formulas with uniformly finite fibers. This gives the entire positive ordinary range and a proof of the earlier based range. The rank bound is imposed \emph{after} extension.

The parameter convention is important already in rank one. Proposition 3.12 of \cite{BH} states a two-direction conclusion when $r(b/C)=1$, appealing to symmetry in its \S3.1. For $b\in\acl(Ca)\setminus\acl(C)$ the direction with $b$ as object is immediate. For the reverse direction one must specify which side contains $C$. Shami's stable independence allows the object to be taken from $\operatorname{dcl}(Ca)$, see \cite[\S6]{Shami}, \cite[Definition 4.1 and Remark 4.3]{ShamiB} and \cite[Definition 2.14]{ShamiR}. In particular it allows the tuple $(a,c)$ when $c$ is from $C$. Symmetry in this sense does not move $c$ across the partition of a stable formula. The example in Part II shows that the two-direction assertion in \cite[Proposition 3.12]{BH} would be false if both directions were required to be ordinary in the precise sense used here. We return to the very same formula with its two partitions in Part IV.

\subhead{Rank three}
Peretz \cite[Theorem 3, especially Claim 3.2]{Peretz} studied the pattern of ranks along a hypothetical unstable configuration. Mutchnik \cite[Fact 5, Lemma 1 and Theorem 2]{Mut} discusses that argument and gives an existential reduction in higher ranks to finitely many pregeometries. The present proof shares the use of independent amalgamation to prescribe several incidences at once. We derive the rank pattern we need directly. In particular we do not assume the rank-three argument discussed in \cite[footnote 6]{Mut}. Part I, Section 5, recovers the successive ranks $3,3,1$ of \cite[Theorem 3]{Peretz}. The further steps are to duplicate vertices while retaining the types over marked lines and, keeping three flags through one point, to change exactly one of the six remaining prescriptions. Two copies of the unchanged side then give a rank bound which forces recovery on the changed side.

\subhead{The earlier categorical counterexample}
The AI paper \cite[Theorem 1.2, Proposition 7.2 and Remark 7.3]{AI} of the \emph{Open problems in model theory} project already gives a countably categorical supersimple counterexample of finite rank. Its obstruction over $\varnothing$ has ranks $(101,101)$. It answers the general existence questions of \cite[Question 4.7]{FM}, and explicitly leaves the rank-three question open in \cite[\S1.4]{AI}. The graph of \cite[Proposition 7.2]{AI} gives the global failures at those ranks as well. In Part IV we record a further consequence of its construction for the ordinary question at $(101,1)$. These statements about higher ranks provide context. We give independent proofs of all the examples needed for Theorem~\ref{main}.

Part II is closely modeled on \cite[\S\S2--7]{AI}. That paper uses two sorts of points, lines, a bipartite graph on the points, and a predimension with respective weights $101,101,200$ for the three sorts, $-100$ for incidences, $-1$ for edges and $+1$ for triangles. Its essential observation is that on including a common line every edge cost cancels. Over the empty set a single edge still lowers dimension. We use exactly this mechanism, including the strong copies of graphs on a line. For the ranks here we use asymmetric weights $3,4,5$ and incidence costs $2,3$. They require a different closure rule, new sparsity conditions, and estimates for the cost of adding forced rows. In particular the closure of a set of rows can now require three rows to determine a line. Part III replaces freely chosen edges by an extra common center and uses a separate dimension on the colors.

The project describes \cite{AI,Kimfork,DD} as AI work without human verification. For related questions about witnesses over models see \cite[Theorem 9.4]{AI}, the work on stable Kim-forking \cite{Kimfork} and the note on dependent dividing \cite{DD}. The Hexagon paper contributed by Ishida and Takeuchi \cite[Theorem 1.2 and p.~4]{IT} treats dependent dividing via a nonsimple $\mathrm{NTP}_2$ example. Its conclusion concerns a different class of theories.

\subhead{Predimension and independence}
The use of a growth restriction on predimension and a separate amalgamation of three faces goes back to Hrushovski's construction of supersimple categorical structures \cite[\S\S4.2--4.3]{Hr}. See also Marimon \cite[Theorem 6.4]{Mar}, citing Evans \cite[Corollary 2.24 and Theorem 3.6]{Ev}. For stable forking in generic structures compare \cite[\S4]{Ev} and \cite{Pour}, with the discussion in \cite[\S1.3]{AI}. Positive contributions of flags also occur in the predimension of M\"uller and Tent \cite[\S2]{MT}. Here that sign prevents a direct appeal to submodularity of the predimension on all finite sets. For both constructions we prove the comparison inequalities and the independence theorem for the class at hand.

\subhead{Organization}\small
\begin{center}
\begin{tabular}{@{}llr@{}}
\toprule
Part & Main result & Page\\
\midrule
\hyperref[positive]{I} & Stable witnesses in low rank and joint rank invariance & \pageref{positive}\\
\hyperref[sparse]{II} & Countably categorical examples at $(3,4)$ and $(3,1)$ & \pageref{sparse}\\
\hyperref[square]{III} & A limit of types and the general $(3,3)$ example & \pageref{square}\\
\hyperref[conclusion]{IV} & Global assertions and proof of Theorem~\ref{main} & \pageref{conclusion}\\
\bottomrule
\end{tabular}
\end{center}
Sections are numbered within each part. For the general local classification alone it suffices to read Part I, Sections 1--3, Part III, and the transfer argument of Part IV. The rank-invariance argument is independent of both constructions.

\subhead{Conventions}
We use imaginary sorts for canonical bases. Our independence calculations use the finite case of the Lascar inequalities, so $r(uv/A)=r(u/A)+r(v/Au)$ and nonforking is preservation of rank. For background see \cite[Chs.~2, 3 and 5]{Wag}. We use the term \emph{independent family} for a family independent jointly over the indicated base. Juxtaposition denotes concatenation of tuples or union of sets. When we write a tuple as a subset of a closure we mean its entries. In each construction algebraic closure is computed on the displayed real sorts.

We say that two complete pair types \emph{code all finite bipartite graphs} if, given any finite bipartite graph, one can choose the rows and columns so that the first type holds on edges and the second on nonedges. The column may include an enumeration of a base. Any formula distinguishing the types then has the independence property (IP), since one can choose columns indexed by all subsets of the rows. This explains the repeated use of pairs of complete types in the constructions.

\par\endgroup
\division{I}{Positive results and rank invariance}{positive}
\begin{thm}\label{rankone}
If $a$ forks with $b$ over $C$ and $r(a/Cb)\le1$, there is an ordinary stable witness. In particular this holds whenever $m\le2$.
\end{thm}

\begin{thm}\label{switch}
Suppose $p,q$ are complete types over $C$ of ranks at most three. On any infinite $C$-indiscernible sequence of pairs $(a_i,b_i)$ from $p\times q$, the two off-diagonal types have the same joint rank over $C$. More generally, any two nonforking amalgams of fixed extensions of $p,q$ over $D=\acl^{\rm eq}(D)\supseteq C$ have the same rank over $C$.
\end{thm}

In Theorem~\ref{switch}, fixed extensions mean that the two marginal types over $D$ are chosen once and for all, and the amalgams are independent over $D$. Neither marginal need be a nonforking extension from $C$. In fact a difference in joint rank would require both extensions to fork.

\Needspace{7\baselineskip}\pdfbookmark[1]{1. A stable formula for a rank-one extension}{Isec1}
\head{1. A stable formula for a rank-one extension}
Write $\bar A=\acl^{\rm eq}(A)$, and write $\operatorname{cb}(a/B)$ for the algebraic closure of the canonical base of the Lascar strong type over $\bar B$. We use the canonical base criterion \cite[Fact 2.22]{BPW}, \cite[Fact 1.7]{AKP}, elimination of hyperimaginaries for supersimple theories \cite[Corollaries 5.9--5.11]{BPW}, independence amalgamation over algebraically closed sets in imaginary sorts, and finite rank additivity. In particular equality of type over an algebraically closed set in imaginary sorts suffices for equality of Lascar strong type there. We use two consequences of the canonical base criterion. If $u\ind_B D$ then $\operatorname{cb}(u/BD)=\operatorname{cb}(u/B)$. If also $u\ind_D B$ then this set is contained in $\bar D$. For any algebraically closed set of finite rank a finite tuple of maximum rank generates it up to algebraic closure. In the sequel, $\bar A$ always includes the parameters named for the calculation. Thus when we name $C$ we use the same conventions for the expanded theory.

\begin{lem}\label{thin}
If $r(u/e)=1$ and $e\subseteq\operatorname{cb}(u/e)$, for finite tuples $u,e$, then some parameter-free $\theta(u;e)$ in this joint type excludes $K_{h,h}$ for a finite $h$, with distinct entries on each side.
\end{lem}
\begin{proof}
Otherwise every finite fragment of the type has arbitrarily large such graphs. By compactness, Ramsey and compactness again there is an indiscernible sequence of pairs $(u_i,e_i)$ with both coordinates varying and all off-diagonal pairs of the given type. Use the order $\omega+\omega$, an initial segment followed by a tail. Write $D$ for the algebraic closure of the initial segment.

The tail is indiscernible over $D$. Indeed equality of types over all conjugates over the initial segment of a finite algebraic parameter tuple is an invariant equivalence with finitely many classes on increasing blocks. Successive disjoint blocks are equivalent by indiscernibility and finiteness. Take a common later block for any two blocks. The type of each tail term over the initial segment and finitely many later terms is finitely satisfiable in the initial segment. Place a term there after the finitely many initial parameters being tested. This gives nonforking over the initial segment in the reverse order, hence independence as a sequence by symmetry and transitivity, also over the algebraic closure. A varying coordinate is nonalgebraic over $D$ by indiscernibility.

For an off-diagonal tail pair write $u',e'$ for its coordinates. Then
\[
         1\le r(u'/D)=r(u'/De')\le r(u'/e')=1 .
\]
Thus $u'\ind_{e'}D$ as well as $u'\ind_D e'$. Hence $e'\subseteq\operatorname{cb}(u'/e')\subseteq D$, impossible.
\end{proof}

\noindent A formula excluding such a complete bipartite graph is stable, since a long enough half-graph contains one. This gives a direct connection with the criterion in \cite[\S3.2.1]{BH}. If $e\notin\bar u$, then the pair $(e,u)$ satisfies the two nonalgebraicity requirements there. On any nonconstant $e$-indiscernible sequence through $u$ the first $h$ entries already determine $e$ up to fewer than $h$ choices, by the forbidden graph. Here we will use the uniform graph bound itself. Formulas on imaginary sorts can be pulled back to representatives when necessary.

\Needspace{7\baselineskip}\pdfbookmark[1]{2. Letting the base vary}{Isec2}
\head{2. Letting the base vary}
We prove Theorem~\ref{rankone}. If $a\in\acl(Cb)$, use a uniformly finite-fiber formula over $Cb$ and remove any of its finitely many solutions in $\acl(C)$ by negating formulas isolating their finite orbits over $C$ with uniform fiber bounds. The removals miss $a\notin\acl(C)$. All formulas are stable with all parameters varying, by uniform finite fibers, and the instance forks.

Otherwise $r(a/Cb)=1$. Take a finite tuple $e$ generating $\operatorname{cb}(a/Cb)$. This is possible even for infinite $C$ since for some finite $B_0\subseteq Cb$ we have $a\ind_{B_0} Cb$, whence the canonical base is contained in $\bar B_0$. We have $e\in\acl(Cb)$, $e\notin\acl(C)$, $r(a/e)=1$ and $\operatorname{cb}(a/e)=\bar e$. Apply Lemma~\ref{thin}. Choose a parameter-free $\eta(w;y,z)$ with uniformly bounded $w$-fibers whose solutions at $b,c$, for finite $c$ from $C$, are the conjugates of $e$ over $Cb$. To do this, start with any algebraic formula, separate the other finitely many solutions by formulas from the type, and conjoin the assertion that the fiber has size at most its size at the chosen parameters. Then
\[
        \psi(x;y,z)=\exists w\,[\eta(w;y,z)\land\theta(x;w)]
\]
is stable by \cite[Lemma 3.13]{BH}, compare \cite[Lemma 1.2]{CP}. In an order pattern one can enumerate the boundedly many choices on each column, padding by an empty relation, and use stability of finite disjunctions on the expanded columns.

\subhead{Removing algebraic exceptions}
Fix a solution $e'$ of $\eta$ there. No $u\notin\acl(C)$ independent of $b$ over $C$ can satisfy $\theta(u;e')$. Otherwise choose $h$ distinct copies of $e'$ over $Cu$ jointly independent from $u$ over $C$, using nonforking extension. Then take $h$ distinct copies of $u$ over $C$ and all those copies of $e'$, contradicting the forbidden graph. Moreover fewer than $h$ elements of $\acl(C)$ satisfy $\theta(x;e')$. If there were $h$, copy $e'$ over $\acl(C)$ to obtain the same contradiction.

Thus there are only finitely many algebraic exceptions in $\psi(x;b,c)$. Remove them as in the algebraic case. These restrictions can use additional finite parameters from $C$ and have uniformly finite excluded fibers also when those parameters vary. Every realization now forks over $C$. By compactness the instance entails a finite disjunction of forking formulas over $Cb$, so itself forks. This proves the theorem. \hfill$\square$

\Needspace{7\baselineskip}\pdfbookmark[1]{3. Transfer and the negative examples}{Isec3}
\head{3. Transfer and the negative examples}
To obtain the based positive assertion when $n\le2$, apply Theorem~\ref{rankone} with $a,b$ reversed. Fix the base parameters, transpose and restrict the new row variable to a suitable formula of $\tp(a/C)$. Indeed no $a'\equiv_C a$ satisfying the transposed instance can be independent of $b$ over $C$, by automorphism invariance and symmetry. Compactness gives the restriction. Transposition here keeps the base fixed.

For both local questions one can reduce to finite bases, as in \cite[proof of Corollary 4.4]{PW}, compare \cite[Remark 7.6]{BFM}. Choose finite $c\subseteq C$ with $ab\ind_c C$. The ranks and forking status are unchanged. A witness over $c$ still forks over $C$, since $a'\ind_C b$ and $b\ind_c C$ would imply $a'\ind_c b$. For the based question one can then name $c$.

For later use, each negative example propagates upwards in both ranks. Adjoin a disjoint pure infinite sort and independent tuples in that sort of lengths $m'-m,n'-n$. In the examples we have a forking and an independent joint type with identical marginal types and identical stable decisions. Use fixed disjoint tuples on the two sides throughout each finite graph and take the same expansion at any limit. Types on the new sort combine freely with old types by separation of languages, so the graph arguments and convergence persist. Ranks add, and countable categoricity is preserved when present. A based example over the empty set obtained by separation from an independent type can also be transposed, since stability is symmetric. In the ordinary examples the designated base is carried with the column.

\subhead{From rank invariance to stable formulas}
For countably categorical theories over a finite base, take the union of the joint orbits on two prescribed marginals on which forking holds. The union is definable. Every realization of an instance with the prescribed column forks with that column, hence the instance forks by compactness. In an order pattern every row and column occurs in a positive pair after discarding possible endpoints. Extraction would then give an indiscernible sequence inside the marginals, with one direction independent and one forking. The corresponding ranks differ by finite additivity. Theorem~\ref{switch} makes this defining formula stable after restriction to the orbits. More generally, on fixed $p,q$ the same conclusion holds if the independent locus is relatively open in the space of joint types over the base. It is always relatively closed, since for fixed column type each forking instance excludes a relative open set of pairs from the independent locus. A relative clopen definition can be restricted to formula neighborhoods of the marginals to make it stable by compactness, then restricted further on the row side to ensure forking of the instance.

\Needspace{7\baselineskip}\pdfbookmark[1]{4. The common parameter}{Isec4}
\head{4. The common parameter}
For Theorem~\ref{switch} name $C$, calculating all ranks over it. Suppose the two amalgams have different ranks.

\begin{lem}\label{gap}
If $D=\bar D$, $b\equiv_D b'$, $a\ind_D b$, $a\ind_D b'$ and $r(ab)<r(ab')$, then
\[
 0<r(a/D)<r(a/b)<r(a),\quad 0<r(b/D)<r(b/a)<r(b).
\]
\end{lem}
\begin{proof}
Algebraicity over $D$ prevents variation. Independence gives $r(a/D)=r(a/Db)\le r(a/b)$ and the rank variation gives $r(a/b)<r(a/b')\le r(a)$. If $r(a/D)=r(a/b)$, then $a\ind_b D$ and $\operatorname{cb}(a/D)\subseteq\bar b$. Move $b$ to $b'$ over $D$ to obtain the same containment in $\bar b'$. Thus $r(a/b')\le r(a/D)$, impossible. Here $r(a/\operatorname{cb}(a/D))=r(a/D)$ and $r(a/Db)=r(a/D)$ give the rank bound. To interchange the roles first move $b'$ to $b$ over $D$.
\end{proof}

If we start with a switch on an indiscernible sequence, stretch it to one with order type $\omega+\omega$. Let $D$ be the algebraic closure of the initial segment. The tail is indiscernible over $D$ and independent as a sequence of pairs over $D$. For independence use finite satisfiability of each term over the initial segment and finitely many later terms in the initial segment, and symmetry. For indiscernibility, fix a finite algebraic parameter tuple over the initial segment. Equality of types over all its conjugates is an invariant equivalence with finitely many classes on increasing blocks of a fixed length. Two successive disjoint blocks must be equivalent by indiscernibility and finiteness. Any two blocks have a common later block.

This reduction allows us to work with free choices of pair types by the independence theorem. Compare the configuration in \cite[Theorem 3 and Claim 3.2]{Peretz} and the use of amalgamation in \cite[\S3, Lemma 1]{Mut}. We will first determine the rank of the common parameter and then use more than one copy of it.

In either formulation the two marginal types $P,Q$ over $D$ admit independent amalgams of distinct original ranks. Lemma~\ref{gap} gives marginal ranks three, ranks one over $D$, and joint ranks five and six. For any rank-five choice $a,b$, let $F=\operatorname{cb}(b/a)$. Then $r(b/F)=2$. Keeping $a$ fixed, take a rank-six choice $a,b'$. Now $r(b'/F)=3$, and $F$ is independent over $D$ of $b$ and of $b'$. Lemma~\ref{gap} applied to a finite generating tuple for $F$ and to $b,b'$ gives $r(F)\ge3$, so
\[
             \operatorname{cb}(b/a)=\bar a,\qquad
             \operatorname{cb}(a/b)=\bar b.
\]

Take any independent $a,a'\models P$ over $D$. By independence amalgamation take $b_0,b_1\models Q$, each independent of $aa'$ over $D$, of the same type over $\overline{Da}$, with
\[
 r(ab_0)=r(ab_1)=r(a'b_0)=5,\qquad r(a'b_1)=6.
\]
The same type over $\overline{Da}$ is ensured by prescribing the same extension on that side in both amalgamations. If $r(b_0/aa')=2$, its canonical base over $aa'$ equals that over either point, so the preceding display gives $\bar a=\bar a'$, impossible. Thus $r(b_0/aa')=1$. Applying Lemma~\ref{gap} with $a$ named over the common base $\overline{Da}$ gives $r(b_1/aa')=1$ too, since $r(b_i/a)=2$. Indeed $r(b_i/aa')\ge1$ by independence over $D$, and $a'\ind_{Da}b_i$. Now $r(a/a'b_1)\ge1$ by the same independence, so
\[
 r(aa')+1=r(aa'b_1)\ge r(a'b_1)+1=7.
\]

\Needspace{7\baselineskip}\pdfbookmark[1]{5. Lines and flags}{Isec5}
\head{5. Lines and flags}
Since $b_0\ind_{aa'}D$, the set $L_Q=\operatorname{cb}(b/D)$ lies in $\overline{aa'}$, so $r(L_Q)\le4$ as $r(aa'/D)=2$. Here $b_0$ has rank one over $aa'$ even after adjoining $D$, and the canonical base over $D$ is common to all realizations of $Q$. Both amalgams of $P,Q$ remain independent over $L_Q$ since $b\ind_{L_Q}D$ and $b\ind_D a$. Lemma~\ref{gap} gives $r(a/L_Q)=1$, so $L_P=\operatorname{cb}(a/D)\subseteq L_Q$. By symmetry they agree. The rank-six amalgam forces rank at least four for their common value.

Represent this common set by a finite tuple $L$, called a line. Use $P,Q$ henceforth for the restrictions to $\bar L$. Applying the calculation for $aa^\prime$ again over $\bar L$, and also with the roles reversed, gives the following rules, also valid on all conjugate lines. We use $X$ and $Y$ for the respective original orbits, allowing them to coincide.

\begin{enumerate}\setlength{\itemsep}{3pt}
\item A point of the indicated $P$- or $Q$-type on a line has rank one over it and canonical base $\bar L$. Two independent realizations of the same indicated type over $\bar L$ have original joint rank six and recover $L$ algebraically.
\item Fix the rank-five independent amalgam on $\bar L$. There is also a rank-six independent amalgam with the same marked marginals. Call any conjugate of the rank-five choice with its line a flag and the point pair an edge. For every such pair we have 
\[
        \operatorname{cb}(x/y)=\bar y,\qquad \operatorname{cb}(y/x)=\bar x. \tag{1}
\]
On a line we can prescribe flags from a new point to any finite independent family of the opposite indicated type by the independence theorem over $\bar L$, keeping the new point independent of the family over $\bar L$.
\item If $(x,y,L)$ is a flag, then
\[
 r(L/x)=r(L/y)=2,\qquad r(L/xy)=1.
\]
Take $L'$ a copy over $\overline{xy}$, independent of $L$ there. Then $r(xyLL')=7$. If $r(y/xLL')=1$, the canonical bases over $xL$ and $xL'$ agree, forcing $\bar L=\bar L'$, impossible. Thus $y\in\overline{xLL'}$. The same argument for $x$ over $L,L'$ gives $x\in\overline{LL'}$. Consequently
\[
        r(LL')=7,\quad x,y\in\overline{LL'},\quad
        L\ind_x L',\quad L\ind_y L'.                             \tag{2}
\]
\end{enumerate}

For comparison with \cite[Theorem 3]{Peretz} and \cite[Fact 5]{Mut}, take the $b$-coordinates from the independent tail of Section 4. The first two have joint rank six and recover $L$. Every further coordinate has rank one over its predecessors, since it has rank one even over $D$ and those predecessors. This recovers the $3,3,1$ pattern. It is the configurations built from several conjugates of $L$ below that will rule it out.

\textbf{Projection observation.} Suppose $u$ on $H$ forms an edge with $y$, $H\ind Dy$, and $y\notin\bar D$. Then
\[
             u\in\overline{Hy},\qquad r(u/HD)=1.                \tag{3}
\]
Indeed $r(y/H)=3$, $r(u/H)=1$, and $r(y/u)=2$, giving algebraicity. If $u\in\overline{HD}$ then $u\ind_D y$, while $u\ind_y D$ by the first algebraicity. Hence $\operatorname{cb}(u/y)\subseteq\bar D$, contradicting (1).

\Needspace{7\baselineskip}\pdfbookmark[1]{6. Duplicating a vertex}{Isec6}
\head{6. Duplicating a vertex}
Fix an enumeration of $\bar L$ including the chosen finite generator. Transfer the enumeration and the types on it by automorphisms. All rank counts of a marking use just its finite generator. Amalgamation applies to the full enumeration by compactness. Recovery throughout means membership in algebraic closure, without a uniqueness requirement.

We first explain the shape of the configuration. Put a $Y$-point at each vertex of a finite simplex, a line on each edge of the simplex, and an $X$-point on each triangular face. An edge of the simplex here indexes a line. The model-theoretic edges are between the face points and the vertices. Doubling one vertex creates all faces containing its copy. The constraint is that the original vertices and the copy must still be independent over the named base.

We construct independent $Y$-points $y_i$ with a line $L_{ij}$ for each pair and an $X$-point $x_{ijk}$ for each triple, all indices distinct. The two endpoints on each line are independent realizations of the same transported $Q$ over its algebraic closure. Each triple point makes flags with both endpoints on each of its three lines. We mark each line by an enumeration of its algebraic closure, carrying the original $P,Q$. All marked lines at a vertex have the same type over the algebraic closure of that vertex. Each line is algebraic over its endpoints. Two lines at a vertex are independent over that vertex, since their other endpoints are independent there. They recover the triple point, as explained below.

Start with two independent $Q$-points over a line. To duplicate vertex $s$, first construct a new line $H$ at $y_s$. For each $j\ne s$ we want a point $u_j$ on $H$ and $L_{sj}$ making flags with $y_s$ on both and with $y_j$ on $L_{sj}$. We construct a type of $H$ over each separate branch. For this single requirement choose $u_j$ on $L_{sj}$ by rule 2, independent of the endpoints over the line. Take the marked $H$ to be a copy of the marked $L_{sj}$ over $\overline{y_su_j}$ independent there of $L_{sj}y_j$. By (2), $u_j$ is recovered from $H,L_{sj}$. Counting first $u_j$ and then $H$ gives
\[
            r(H/y_s y_j L_{sj})=1+1=2 .
\]
All these prescriptions for the whole enumeration of $\bar H$ agree over $\bar y_s$. The tuples $y_jL_{sj}$ are independent over $\bar y_s$. Amalgamate there, including the algebraic witnesses by transport, to obtain all the requirements with $H$ independent of the old diagram over $y_s$.

Let $Z$ be the other vertices. As $H\ind Z$, (3) gives $u_j\in\overline{Hy_j}$. We have $r(y_s/HZ)=1$ by additivity, since $r(y_sH/Z)=3+2$ and $r(H/Z)=4$. Take $y_{s'}$ a copy of $y_s$ over $\overline{HZ}$ independent of $y_s$ there, transporting its old incidences. Then $y_s,y_{s'}$ are independent over $H$ and recover it. Thus
\[
                  r(y_sy_{s'}/Z)=4+1+1=6.
\]
Set $L_{ss'}=H$ and $x_{ss'j}=u_j$. The transport fixes $u_j$ and $\bar H$, so the required flags and endpoint types persist. In particular all $u_j$ have the same $P$-type on $H$ since we transported the markings when choosing $H$. At $y_s$ the new marked line has the required type by its prescription, and at $y_{s'}$ this follows by transport. At an old $y_j$ the transport fixes $\bar y_j$. It fixes all data of the subdiagram on $Z$ because they are algebraic over $Z$.

For every triple the two lines through any of its vertices have rank seven together and recover both shared points. Indeed they are independent over the vertex, and the triple point is recovered by the canonical base argument of (2), using its rank one over either line with the vertex. The vertex is recovered in the same way. In particular all old data are algebraic over the old vertices, as used in the induction.

\Needspace{7\baselineskip}\pdfbookmark[1]{7. Five vertices and a second line}{Isec7}
\head{7. Five vertices and a second line}
Build vertices $1,2,3$ by the previous construction. Write $x=x_{123}$. Duplicate vertex $1$ to obtain $a$, then duplicate $a$ to obtain $b$. Put
\[
              H=L_{ab},\qquad u_i=x_{abi}\quad (i=1,2,3).
\]
Over $x$ the three lines $L_{12},L_{13},L_{23}$ are independent of rank two each. Indeed they recover $y_1y_2y_3$ of rank nine and lie in its algebraic closure. They have the same marked type over $\bar x$. At the first duplication the new line was a copy of the old line over the closure of the flag endpoints, and the third line was obtained by transport fixing $\bar x$.

\subhead{Choice of the marginal types}
For $1\le i<j\le3$ we need
\[
                x,\quad x_{aij},\quad x_{bij}                    \tag{4}
\]
to realize the same transported $P$ over $\overline{L_{ij}}$. At the first duplication producing the triangle, $x$ has the correct type on all three lines, by the two transports fixing it. When duplicating $1$ to $a$, choose the marginal of $x_{a1j}$ on $L_{1j}$ to be that of $x$. This is possible with the two endpoint types by the preceding construction. On $L_{23}$ the new point is a copy of $x$ over $\overline{y_2y_3}$. When duplicating $a$ to $b$, all three lines are fixed with their algebraic closures. This proves the assertion. Moreover (4) is independent over $\overline{L_{ij}}$. Each point is algebraic over $y_iy_j$ with its own third vertex. Its rank over $y_iy_j$ is at most one by the line and is positive since it forms an edge with the independent third vertex. Thus the three points are independent over $y_iy_j$, each of rank one. Their ranks over $\overline{L_{ij}}$ are also one, so independence descends.

\subhead{The change of one prescription}
Write $t_{ij}=L_{ij}$, $w^s_{ij}=x_{sij}$ for $s=a,b$, and $K^s_i=L_{si}$. Here $a,b$ are vertex indices. Choose $v_{ij}$ of type $Q$ on $t_{ij}$ independently over the marked line of the three points (4). Prescribe flags with $x,w^b_{ij}$ in all three branches. For $w^a_{ij}$ prescribe flags except in branch $12$, where we prescribe the rank-six amalgam. This uses independence amalgamation over the marked line. In particular
\[
                       r(v_{12}w^a_{12})=6.                      \tag{5}
\]
The following are the prescribed joint ranks with $v_{ij}$, with the exceptional entry in the middle row.
\[
\begin{array}{c|ccc}
 ij &12&13&23\\ \hline
 x &5&5&5\\
 w^a_{ij}&{\bf 6}&5&5\\
 w^b_{ij}&5&5&5
\end{array}
\]
All these choices are made separately for now. The next step puts the three $v_{ij}$ on a common line through $x$. The last row will give a dependence involving all three. The middle row will then force recovery of more rank than is available.

\Needspace{7\baselineskip}\pdfbookmark[1]{8. The common auxiliary line}{Isec8}
\head{8. The common auxiliary line}
For each branch take a copy $M$ of its marked $t_{ij}$ over $\overline{xv_{ij}}$, independently of the branch data there. Rule 3 recovers $v_{ij}$ from $M,t_{ij}$. The copy adds two ranks over the branch, one for $v_{ij}$ and one for $M$. Thus it is independent over $x$ of the branch
\[
                       t_{ij}, x, w^a_{ij},w^b_{ij}.
\]
The three marked copies of $M$ have the same type over $\bar x$ because the source lines do and the copies are made over $\overline{xv_{ij}}$. We will amalgamate these prescriptions over $\bar x$.

For $i=2,3$, on $L_{ai}$ the two triple points with third vertices in $\{1,2,3\}\setminus\{i\}$ have the same marginal over $\overline{L_{ai}}$. Indeed the transport taking $1$ to $a$ took $x$ to $x_{a23}$ and fixed $x_{a1i}$. Before transport these two source points had the same marginal on $L_{1i}$ by our choice. They are independent over $L_{ai}$ by the third-vertex argument of Section 7. They therefore recover $L_{ai}$. The lines $L_{a2},L_{a3}$ recover $y_a$. Transporting to $b$ gives the identical conclusion for $y_b$.

Thus the three enlarged sets together recover all five vertices and have total rank fifteen. Each branch has rank $4+3=7$, including the common $x$ of rank three. Thus
\[
 15=r\big((t_{ij},x,w^a_{ij},w^b_{ij})_{ij}\big)
       \le 3+3(7-3)=15 .
\]
Equality gives joint independence of the three branches over $x$. This justifies the amalgamation by the independence theorem. Transport $v_{ij}$ with its branch. The branch tuples contain the whole old diagram in their joint algebraic closure. Hence $M$ adds two over the old diagram. In particular $H$ is independent of $M$ and the original triangle jointly, since $H$ is algebraic over $y_a y_b$ and $M$ is independent over $x$ of all old data.

\subhead{What the two unchanged branches give}
Let $Y=y_1y_2y_3$, $U=(u_i)$, $V=(v_{ij})$, $T=(t_{ij})$, and
\[
 D_s=H\,y_s\, U\, (K^s_i)_i\,(w^s_{ij})_{ij},\qquad O=HMUV.
\]
We have $r(D_s)\le11$. Count $H$ at four, $y_s,U$ at one each over it and each $K_i^s$ at most one over $y_su_i$ by the flag rule. The lines $K_i^s,K_j^s$ recover $w^s_{ij}$.

In each prescribed flag with $w^s_{ij}$ we have $v_{ij}\in\overline{M w^s_{ij}}$. Indeed $M\ind w^s_{ij}$ by independence over $x$ and $x\ind w^s_{ij}$ from (4) and rule 1. Apply (3) with the colors reversed. Hence
\[
       V\subseteq\overline{D_bM},\qquad
       v_{13},v_{23}\in\overline{D_aM}.                         \tag{6}
\]

\Needspace{7\baselineskip}\pdfbookmark[1]{9. Duplicate the unchanged vertex}{Isec9}
\head{9. Duplicate the unchanged vertex}
The crucial point is to recalculate the dependence of $U,V$ using two unchanged vertices. We have $r(HYM)=4+9+2=15$ and $r(y_b/HYM)=1$ by the duplication and the choice of $M$. The tuples $x,T,U,V$ are algebraic over $HYM$. Take a copy $D_{b'}$ of $D_b$ over $\overline{HYM}$ independently of $D_b$ there. Thus $O$ is fixed, and
\[
             r(D_bM)=r(D_{b'}M)\le15,\qquad
             O\subseteq\overline{D_bM}\cap\overline{D_{b'}M}.
\]

For each $i$, $K_i^b$ has rank one over $HYM$. Indeed it recovers $y_b$ together with $H$, since $H,K_i^b$ are distinct lines through $y_b$ with different algebraic closures, and $y_b$ has rank one with full canonical base over each. Distinctness also follows from the original independence of $y_a,y_b,y_i$ and line recovery. Its upper bound of one over $HYM$ follows from algebraicity over $y_i y_b$. Hence the two copied lines have different algebraic closures and recover $y_i$ by the same argument. Consequently $D_bD_{b'}M$ recovers $HYM,y_b,y_{b'}$ of total rank seventeen. By submodularity
\setcounter{equation}{6}\begin{equation}\label{circuit}
                     r(HMUV)\le 15+15-17=13 .
\end{equation}

\subhead{Five of the coordinates}
Put $B=xH$. The three $t_{ij}$ are independent of rank two over $BM$, by independence over $x$ and the independence choices of $H,M$. The three $v_{ij}$ have rank one each over $BM$ by the flag rule on $M$ and $H\ind YM$ together with $v_{ij}\in\overline{M t_{ij}}$. They are independent there by independence of their lines.

It helps here to draw a second triangle. Put one of the three $t$'s and its $v$ at each corner. The side between the corners $ij$ and $ik$ is labeled by $y_i,u_i$.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(315,116)
\color{ink}\linethickness{.6pt}
\put(68,88){\line(1,0){180}}
\put(68,88){\line(3,-2){90}}
\put(248,88){\line(-3,-2){90}}
\put(68,88){\circle*{4}}\put(248,88){\circle*{4}}\put(158,28){\circle*{4}}
\color{black}
\put(68,103){\makebox(0,0){$t_{12},v_{12}$}}
\put(248,103){\makebox(0,0){$t_{13},v_{13}$}}
\put(158,13){\makebox(0,0){$t_{23},v_{23}$}}
\put(158,100){\makebox(0,0){$y_1,u_1$}}
\put(106,49){\makebox(0,0)[r]{$y_2,u_2$}}
\put(210,49){\makebox(0,0)[l]{$y_3,u_3$}}
\end{picture}
\end{center}
For an edge of the triangle with vertices $t_{ij},t_{ik}$, its two labels are the common point $y_i$ and its projection $u_i\in\overline{Hy_i}$. Over $xM$ and either incident line, $y_i$ has rank one, even adding the third line not incident with this edge. Indeed use the flag on that line, independence of $M$ over $x$ and the independence of the third line from the first two over $xM$. Thus (3) shows that $u_i$ retains rank one over those data and $H$. Moreover $y_i$ is recovered there from $u_i$. Indeed $y_i$ has rank one there, and $u_i\in\overline{Hy_i}$ has exhausted that rank.

\Needspace{7\baselineskip}\pdfbookmark[1]{10. Recover the changed coordinate}{Isec10}
\head{10. Recover the changed coordinate}
Here are the ranks for the particular five coordinates we need. Over $BM$, $v_{13},v_{23},u_3$ have rank three. Indeed $v_{23}$ has rank one over $BMt_{13}$. Given $BMt_{13}$, the pair $v_{23},u_3$ recovers $t_{23}$ since it recovers $y_3$, and $y_3,v_{23}$ are independent on $t_{23}$ with the same marked marginal. Independence follows since $v_{23}$ is algebraic over $Mt_{23}$ and $y_3$ retains rank one over $xMt_{23}$. Thus the pair has rank two over $BMt_{13}$, since $t_{23}$ does. This also gives rank two over $BMv_{13}$ since $v_{13}\in\overline{Mt_{13}}$ and each coordinate has rank at most one over $BM$.

The first three coordinates are algebraic over $BMt_{13}t_{23}$. Likewise $u_1,u_2$ recover $t_{12}$ over $BMt_{13}t_{23}$ by recovering $y_1,y_2$. Thus they have rank two even over those data. We have proved
\[
          r(Uv_{13}v_{23}/xHM)=5.
\]
Since $H\ind M$, the tuple $HMU v_{13}v_{23}$ has rank at least $8+5=13$, by dropping $x$ from the conditioning set. By \eqref{circuit} this leaves no rank for the missing label, even without $x$. By (6),
\begin{equation}\label{recover}
             v_{12}\in\overline{HMU v_{13}v_{23}}
                        \subseteq\overline{D_aM}.
\end{equation}

\Needspace{7\baselineskip}\pdfbookmark[1]{11. The changed branch recovers too much}{Isec11}
\head{11. The changed branch recovers too much}
Write $w=w^a_{12}$, $v=v_{12}$, $t=t_{12}$. We first show
\[
                 r(wMv)=8,\qquad tx\subseteq\overline{wMv}.
\]
By (2), $M\ind_v t$. Also $w\ind_{tv} x$ since $x,w,v$ are independent over $t$. The choice of $M$ gives $M\ind_{xtv}w$. Thus $w\ind_{tv}xM$ and $M\ind_v tw$. Now $r(vw)=6$ by the changed prescription (5), and $r(M/vw)=r(M/v)=2$. This proves the first assertion. On the other hand,
\[
             r(wMvtx)=r(wMt)\le r(Mt)+r(w/t)=7+1=8,
\]
since $M,t$ recover $v,x$. This proves the second assertion. The rank-six prescription is used precisely here.

By \eqref{recover} and $w\in D_a$ we now have $t,x\in\overline{D_aM}$. Hence $D_aM$ recovers $y_1,y_2$, using $t,K_i^a$ at each of these two vertices. It also recovers $y_3$, since
\[
                              y_3\in\overline{xK_3^a}.
\]
Indeed $x\ind_{y_3}K_3^a$ since $K_3^a$ is algebraic over $y_3 y_a$ and $y_a\ind Y$. If $y_3$ retained rank one over $K_3^a$ after naming $x$, then $x\ind_{K_3^a}y_3$ too. Thus $\operatorname{cb}(x/y_3)=\bar y_3$ would lie in $\overline{K_3^a}$, a contradiction.

The tuple $H,Y,y_a$ has rank $4+9+1=14$ by the duplication producing $b$. The auxiliary line $M$ adds two over the old diagram and therefore two here, since $x\in\bar Y$. Consequently
\[
       \boxed{16=r(HYy_a M)\ \le\ r(D_a M)\ \le\ 11+4=15.}
\]
This proves Theorem~\ref{switch} and completes the positive results. \hfill$\square$

\division{II}{The countably categorical example}{sparse}
\begin{thm}\label{cats}
A countably categorical finite-rank supersimple theory in a finite relational language admits both of the following configurations.
\begin{enumerate}
\item A forking pair of singletons of ranks $(3,4)$ over $\varnothing$ with no based stable witness.
\item A forking pair of singletons of ranks $(3,1)$ over a singleton with no ordinary stable witness.
\end{enumerate}
In both configurations every forking witness in the indicated partition has the independence property.
\end{thm}
We use the independence criterion of Kim and Pillay \cite[Theorem 4.2]{KP} in the form of \cite[Fact 4.1]{FM}. In both Part II and Part III we construct an invariant relation on small sets with symmetry, monotonicity, base monotonicity, transitivity, finite character, local character, existence of independent copies and independence amalgamation over models. The criterion gives simplicity and identifies the relation with nonforking. The finite local character proved here gives supersimplicity.

The point-line construction follows the strategy of \cite[\S\S2--7]{AI}. We first prove comparison inside a finite diagram, then preservation of the restrictions under gluing. In particular no comparison in a union is used before its preliminary conditions have been checked.

\subhead{The choice of restriction}
In a diagram with one row $x$ we need to allow graphs of density approaching three edges per vertex on the lines through $x$, with each edge represented by a separate column. The incidence graph of lines and columns is then a subdivision. Every subgraph has a vertex of degree at most two. 

We impose this degree condition on the entire incidence graph of lines and columns. It gives one unit of available payment per column for positive row increments. The difficulty is that a union of two such graphs can acquire a subgraph of minimum degree three. We show that strength rules this out by combining a relative deletion procedure with a weighted estimate at each row.

\subhead{Guide to the estimates}
Sections 2--4 bound the total cost of closing a set, even though individual row insertions may have positive cost. Sections 5--7 give comparison for weak sets and isolate its equality cases. Sections 8--10 establish the relative degree and row bounds needed in the amalgams. Sections 11--14 give the generic and verify the independence criterion. Section 15 computes both counterexamples.

\Needspace{7\baselineskip}\pdfbookmark[1]{1. Finite diagrams}{IIsec1}
\head{1. Finite diagrams}
Use rows $X$, columns $Y$, lines $L$, incidence relations $I_X,I_Y$ and a graph $R\subseteq X\times Y$. A flag is an edge with a supporting line incident with its two endpoints, counted once per support. For any induced subset put
\[
 \boxed{\delta=3|X|+4|Y|+5|L|-2|I_X|-3|I_Y|-|R|+\#\text{flags}.}
\]
On a single line the two point contributions are $3-2=4-3=1$, and the last two terms cancel. Thus a row and a column together with the line cost $5+1+1=7$, exactly their independent rank. An edge without the line costs six. The work below is to ensure that putting arbitrarily many such choices on the same line does not lower these ranks.

We write $AB$ for union, $\delta(B/A)=\delta(AB)-\delta(A)$. Distinct lines share at most one column. If they share a column, they share at most one row, which must be adjacent to the column.

A set is closed if it contains every point on two of its lines and every line through two of its columns, three of its rows, two rows and a column, or a nonadjacent row and column of the set. Write $\hull P$ for the least closed superset. A closed $A$ is weak ($A\wk D$) if $\delta(W/A)\ge0$ for every closed $W\supsetneq A$ in $D$, and strong ($A\st D$) if all these inequalities are strict.

\subhead{Four restrictions}
\begin{enumerate}\setlength{\itemsep}{2pt}
\item[(S)] The bipartite graph $I_Y$ is 2-degenerate. Each nonempty subgraph has a vertex of degree at most two.
\item[(T)] No three lines through a row are joined in pairs by three distinct columns.
\item[(F)] For three lines $J,H_1,H_2$ through a row, if $J$ meets $H_1,H_2$ in distinct columns, the two $H_i$ have no second common row.
\item[(G)] For any set $T$ of $t\ge7$ lines through a row, put $d_y=|\{J\in T:y\in J\}|$. Require
\[
 G(T)=\sum_y g(d_y)\le 3t-9,\qquad g(d)=(2d-3)_+ .
\]
\end{enumerate}
These are the preliminary diagrams. For $\K$ also require $|W|<3^{\delta(W)}$ on every nonempty closed $W$. All conditions pass to closed subdiagrams. We use preliminary diagrams until growth is checked.

\Needspace{7\baselineskip}\pdfbookmark[1]{2. The cost of inserting a row}{IIsec2}
\head{2. The cost of inserting a row}
For a new row $x$ on $t\ge2$ present lines let $d_y$ count these lines on the present column $y$. Its increment is bounded above by
\[
             3-2t+k,\qquad k=\sum_y(d_y-1)_+ .
\]
Indeed an edge cancels a first supporting flag. The same bound holds using all columns. A column with $d_y\ge2$ is called active at this row.

On the $t$ lines, for each active column choose a tree on its incident lines. Their union is a simple triangle-free graph with $k$ edges. Two edges of a triangle from a common tree would force the third to come from that tree, and three distinct labels violate (T). Hence $k\le\lfloor t^2/4\rfloor$. Indeed, summing the endpoint degrees over all edges gives at most $tk$ by triangle-freeness and at least $4k^2/t$ by Cauchy--Schwarz. In particular $3-2t+k\le0$ through $t=6$.

\subhead{Two estimates for the positive part}
Use the potential $p=(3-2t+k)_+$ for $t\ge2$ and zero otherwise. We also use $p^*=(4-2t+k)_+$ for $t\ge3$ and zero otherwise. Deleting a line on at most two active columns cannot decrease either potential, including at the cutoff since $p=0$ at two and $p^*=0$ at three.

We can disregard one specified pair of lines meeting at one column in the calculation for a row. Delete the incidence of one of them at that column for this row alone. The pair must be among the lines present at insertion of the row. All charges below use this modified calculation if a pair was disregarded. This loses at most one in $k$. Thus $p^*$ after the change still bounds the actual increment, including at $t=2$. If there is no pair to disregard, $p^*$ bounds the increment plus one for $t\ge3$, also for two lines sharing no column.

For the second estimate let $u_{xJ}$ count active columns on line $J$ at $x$. Using $3k=G+\sum_J u_{xJ}$, condition (G) gives
\begin{equation}\label{weighted}
                3p\le\sum_J(u_{xJ}-3)_+ .
\end{equation}
For $t\le6$ this holds by the zero bound already proved. All these estimates hold with incidences or columns omitted, by monotonicity or the same graph proof.

\Needspace{7\baselineskip}\pdfbookmark[1]{3. Deletion and payment}{IIsec3}
\head{3. Deletion and payment}
Consider any list of distinct rows to be inserted, each with its own set of lines present at insertion. Use the final diagram of the procedure for the graph of lines and columns. The row calculations can use all its columns. The two potentials may be mixed and the specified omissions in Section 2 are permitted.

Repeatedly delete a line of current degree at most two if possible. Otherwise delete a column of degree at most two, possible by (S). Restrict all row calculations accordingly. Line deletion causes no drop of potential. At column deletion a drop needs two remaining lines sharing this column and the row. There is at most one such row and its drop is at most one. Thus the initial sum is bounded by a collection of charges with these properties. We omit rows of zero initial potential from the calculation, as their increments are already covered.
\begin{itemize}\setlength{\itemsep}{1pt}
\item Each column is charged at most once, to a pair of lines on it which occur together at the relevant row.
\item Both lines still have degree at least three at that deletion. At the last charge with a given endpoint there are at least two other columns still on that line. Neither was charged earlier (it would have been deleted) or later at that line. Thus at least two columns on a charged line are uncharged at it.
\end{itemize}
Call the two lines the endpoints of the charge. A column uncharged \emph{at} a line may be charged to a pair of other lines. This distinction matters for the reservations below. A telescoping sum suffices even when a deletion raises some potentials. At a column only positive drops need be counted, and one unit is an upper bound on their sum. One may also protect any vertices from deletion, giving priority to unprotected low-degree lines, provided low-degree deletions outside the protected set can exhaust its complement. Then add the final potentials on the protected graph to the bound. The degree assertion applies to unprotected endpoints. In particular, when the remaining two ends of a low-degree column are protected, its deletion can still be charged, but no degree bound on those ends is inferred.

\subhead{The ordinary closure procedure}
The graph used for charging is the full incidence graph on the final hull. For each inserted row, use the lines present at its insertion, and allow all columns in this graph for the upper bound on $k$. This only enlarges the bound, even though the cost of subsequently inserting a column counts its flags again.

Starting after an initial stage described separately in each application, assume all columns on two lines have been inserted and all missing lines see at most three rows. Process all lines seeing three rows first, as one batch. Then process other forced lines. After each individual line immediately insert all columns now on two lines. Each such column is on exactly two present lines and costs at most $4-6+1=-1$. Indeed all columns on two lines were processed before adding the new line. The incident lines share at most one row, hence at most one edge contributes a positive repeat.

When no line is forced, insert one forced row if possible and repeat. At that point every missing line had at most two rows before insertion, and at most one column. Thus each later batch of three-row lines starts with at most one column per such line. The procedure terminates at the hull.

\Needspace{7\baselineskip}\pdfbookmark[1]{4. Accounting for later steps}{IIsec4}
\head{4. Accounting for later steps}
For a line at insertion seeing $r$ rows and $u$ columns the increment is at most
\[
                   5-2r-3u+ru.
\]
If $r=3$ the decrease is at least one. For $r\le2$ a forced line has $u\ge1$ and decrease at least $u-1$. At $r=0,1,2$ the decreases are at least $3u-5,2u-3,u-1$ respectively, with $u\ge2$ in the first case. At $r=u=1$ use the required nonedge to get zero. If $r=2$, any missing flag among these pairs gives a strict excess over $u-1$.

Call a charge initial if its column and both endpoints were present at the end of the initial stage. All other charges are covered by the decreases of the ordinary procedure as follows, assuming at most one preexisting column per line at the start of the first three-row batch. A variant for that first batch is given in Section 6.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item If the column came after both endpoints, pay from its own decrease. Otherwise assign to the later endpoint. For a three-row line use its unit for a column present before its batch. For a column arriving within that batch use the column's decrease. These column payments are disjoint by uniqueness of the charge.
\item A line with $r\le2$ can pay for $u-1$ assignments. A shortage occurs only if all $u$ columns present at insertion were assigned to it. At least two further columns on it are uncharged at this line by Section 3. Each arose after this line was present, on exactly two then-present lines. Reserve half a unit from each such column for the shortage.
\end{enumerate}
A reservation is required only at an endpoint of a charge, since $u\ge1$. The two columns just selected were absent at that line's insertion, because all $u$ columns then present were charged at that line. Both were therefore inserted by the ordinary procedure.

These reservations fit. The column cannot already pay for both earlier endpoints since it is uncharged at the shortage line. If it paid within a three-row batch, this must be a later batch since no shortage line precedes the first batch. All lines of the batch contain the row that triggered it. Two of them sharing the column cannot share a further row to be charged. Hence the other endpoint must be the line already present before the batch, precisely the shortage line, again impossible. There are at most two reservations per column.

In summary let $D_0$ be the diagram after the initial stage, $c_0$ the number of initial charges, $P_0$ the sum of residual potentials in the protected graph (zero without protection), and $s$ the sum of strict excesses in the ordinary procedure. Count in $s$ the surplus of each ordinary column beyond one unit and of each ordinary line beyond its stated allowance, and any difference between the chosen row bound and its actual increment. We have proved
\[
               \delta(\hull{D_0})-\delta(D_0)\le c_0+P_0-s .
\]
Unused payments only improve the bound. In Section 6 the first batch can require additional reservations from $D_0$ and these are explicitly counted there.

\Needspace{7\baselineskip}\pdfbookmark[1]{5. Tests over a weak set}{IIsec5}
\head{5. Tests over a weak set}
Let $A$ be weak and add any set $T$ of new lines followed by all columns on two present lines. Call this the initial stage. The ordinary procedure starts with missing lines seeing at most two rows. By Sections 2--4, the initial increment plus one per possibly charged initial column bounds the increment to the hull from above. This upper bound is nonnegative, strictly positive for $A$ strong and $T$ nonempty. We may use $p$ unless an omission is specified.

For each $J\in T$ let $r_J\le2$ count its old rows. The line costs at most $5-2r_J$, reduced by $3-r_J$ if it sees an old column. Then $r_J\le1$. One can allow one charge against this reduction per such line, since a charged old column must involve a new line.

For a new forced column put $j=|T\cap I_Y^{-1}(y)|$, and $a=0,1$ according as it has no old line or one. Its decrease is at least
\[
                3(j+a)-4-k_{\rm old}
\]
where $k_{\rm old}$ counts repeats of old rows on the incident lines beyond the first occurrence of each. With $a=0$ one has $k_{\rm old}\le 2j-2$ by summing over the new lines after the first. With $a=1$ one has $k_{\rm old}\le2j$. Thus after reserving one unit for a possible charge the net decrease is at least $j-3+a$. In detail, for $a=0$ the bound is $3j-5-(2j-2)$ and for $a=1$ it is $3j-2-2j$. It is always nonnegative, using the pair bound on two lines.

\subhead{A singleton test}
For $T=\{J\}$ each missing row sees at most two initial lines. Disregard their common column if any, using $p^*$. There are no initial charges. Moreover each missing row on two initial lines without a common column gives an extra unit of decrease. Thus over strong $A$, if $J$ contains one old row and one old column, its cost is at most one and it cannot have a fresh column in common with an old line, or a new row in common with an old line without also sharing a column. Likewise a line with two old rows cannot have a fresh column in common with an old line.

\Needspace{7\baselineskip}\pdfbookmark[1]{6. The union estimate}{IIsec6}
\head{6. The union estimate}
For weak $A,B$ put $U=AB$. We prove
\begin{equation}\label{hull}
                       \delta(\hull U)\le\delta(U).
\end{equation}
Use $p^*$, disregarding for each missing row the pair of lines in $U$ through it if there are two sharing a column. Each side supplies at most one line, so no charge has both endpoints in $U$. A missing row on two lines of $U$ without a common column gives strictness.

First insert the set $F$ of all $f$ missing lines on four rows. Each has two rows on each side and no column in $U$, so their decrease is $3f$. Insert all newly required columns, including those already forced by $U$. We reserve one unit per such column for possible charges. For a column $y$ let $j$ count its lines in $F$ and $a\le2$ those in $U$. Its increment including reservation is at most
\[
               5-3(j+a)+k_{\rm old},
\]
now counting repeats in $U$. We bound this by $3(j-3)_+$, strictly for $j\ge4$. In fact for two lines the bound is zero, for three or four it is negative, by $k_{\rm old}\le\binom{j+a}2$. For $j+a\ge5$ use
\[
 k_{\rm old}\le\binom a2+4j-(4-a).
\]
At least $4-a$ rows of the first new line miss the old lines on the column. This gives $j+1-2a+\binom a2$, strictly below $3(j-3)$ for $a=0,j\ge6$, $a=1,j\ge5$ or $a=2,j\ge4$. At $(j,a)=(5,0),(4,1),(3,2)$ use the five-line pair bound, giving zero.

Test $F$ over $A$ alone by Section 5. Each line costs at most one. Here the test is run afresh in the original ambient diagram, so a column in the four-row calculation with $j\ge4$ is forced also in this test, whether or not an old line there belongs to $A$. The net decreases at columns with $j\ge4$ give $\sum_y(j-3)_+\le f$. Thus the initial stage is strictly decreasing if $f>0$ (if the sum vanishes use $3f$ directly).

\subhead{Equality in the union estimate}
In the preceding calculation the only needed strict column comparison is for $j\ge4$. When $j=0,a=2$, the column cannot be charged to a pair in $U$, and if $F$ is empty it need not be reserved unless used later.

The first batch of three-row lines has at most one column per line from $U$, since one side already supplies two rows. Pay any assignment there from the line's unit. For an assignment to a first-batch line at a column inserted in the initial stage use its reservation. One reservation suffices because the column can be charged only once. All other payments follow Section 4. In particular the first batch is completed before any shortage line is processed. This proves \eqref{hull}.

If $F$ is empty, a new column on two lines of $U$ deserves special attention. Its decrease is at least one. A charge using its reservation must have an endpoint in the first three-row batch. We show next how to obtain the strictness needed for independent pairs.

\subhead{When both sets are strong}
Suppose equality holds and $A,B$ are strong. Then $F$ is empty. A missing column on two lines of $U$ has an old line on each side. No line in the first three-row batch can see it. Indeed over the side supplying two rows this contradicts the singleton test of Section 5. Its reservation is therefore unnecessary, since any assignment to a later line is paid by Section 4. This gives strictness, a contradiction.

We have proved that for strong sets with equality, no missing column is on two lines of $U$ and no missing row is on two lines of $U$ without a common column.

\subhead{Why a further argument is needed}
For independent pairs we will also need to exclude a missing line seeing two columns of the union through a row in the intersection. A line with one row and two columns can have decrease just one, exactly the allowance $u-1$ in Section 4. Section 7 obtains the exclusion by comparing a different weak set with the opposite side.

\Needspace{7\baselineskip}\pdfbookmark[1]{7. Comparison}{IIsec7}
\head{7. Comparison}
For weak $A,B$ the full comparison is
\[
 \delta(A)+\delta(B)-\delta(A\cap B)\ge\delta(AB)\ge\delta(\hull{AB}).
\]
We prove the first inequality. A crossing relation meets both differences. A crossing flag whose edge does not cross has its line in one difference and both endpoints in the opposite set. There is at most one per such line by closure. Charge it to a crossing incidence, preferring a column incidence. A crossing edge covers one supporting flag if present. It has at most one support on each side by point closure. We owe one for each crossing edge supported on both sides, called double.

For double edges from rows in $A\setminus B$ to columns in $B\setminus A$ let $T$ be their supporting lines in $B$. Let $t_i$ count lines seeing $i=1,2$ rows of $A$ and $e_i$ count corresponding edges. Let $t_0$ count lines also seeing a column of $A$, all of kind one. Let $s$ count the column ends. Available crossing incidence costs after the first charge are at least
\[
                    2t_1+2t_2-t_0+2s .
\]
Each line counted here lies in $B\setminus A$. It has at least one crossing row incidence, even if its second row belongs to the intersection. A support in the intersection would exclude every other support by point closure. Only the $t_0$ lines could have spent a crossing row unit. Each column end lies on a line of $A$, costing three with at most one spent.

Test $T$ over $A$ as in Section 5. The lines cost at most $3t_1+t_2-t_0$ including old-column charges. Each of the $s$ columns costs at most two including its reservation before incidences to $T$. Each new incidence decreases this by at least two for kind one and one for kind two. A column and new line give at most one double edge since the line and the old support share that column. All other new columns have nonnegative net decreases. Hence
\[
       2e_1+e_2\le 3t_1+t_2-t_0+2s,\qquad e_2\le t_2+2s,
\]
the second by testing just kind two. Averaging gives strict surplus if $t_2>0$. If $t_2=0$ use just half the first bound, giving strict surplus for $s>0$. In detail the average upper bound on $e_1+e_2$ is $(3t_1+2t_2-t_0+4s)/2$, a saving of $(t_1-t_0)/2+t_2$. The opposite orientation uses disjoint incidences. This proves comparison, with equality in its first step precisely for no crossing incidences and every crossing edge supported in the intersection.

\subhead{A crossing column costs at least two}
If there is any crossing column incidence, the first comparison gap is at least two. An unused crossing column incidence itself retains at least two after the first charge. In an orientation using $s\ge1$ columns for double edges, the gap in that budget is at least
\[
            \tfrac12(t_1-t_0)+t_2
\]
by averaging. If $t_2=1$ use $e_2\le s$ and half the first bound to get a gap at least $(3+s)/2$. If $t_2=0$ it is at least $s$ from the first bound alone. For $s=1$ use also $e_1+e_2\le t_1+t_2$, again giving at least two.

\subhead{A line with one old row and one old column}
Let $A$ be strong and $J$ such a line outside $A$. Put $H=\hull{AJ}$. By the singleton test $\delta(H/A)=1$ and $H$ is weak, since every closed extension costs at least one over $A$. We claim that $H$ contains no fresh column on $J$.

Run that test with $p^*$ as in Section 5. All payments must be tight, since a strict saving would put the final cost at most zero over $A$. Every charged row is on $J$. Indeed without a disregarded pair the bound by $p^*$ has a unit of slack whenever the potential is positive, and the pair must include $J$. A fresh column on $J$ cannot occur initially. When it is inserted the two present lines there are $J$ and the just inserted $K$. If they have no row yet in common, its decrease is at least two. At most one charge and one half-unit reservation (for $K$) can use it, impossible. If they already share a row, $K$ cannot be an endpoint of any charge. Such a row would be inserted after $K$, belong to $J$, and give a second common row. Thus $K$ has no shortage and cannot be a three-row line since its unit would be unused. The column cannot pay for the pair $J,K$ or for an assignment within a three-row batch. Indeed $K$ was inserted outside such a batch, so this column could only be preexisting at any later batch, where the assigned line pays. Its unit is unused, again impossible.

\subhead{Application}
Let strong $A,B$ give equality throughout comparison, with strong intersection $A_0$ and weak hull of their union. If a missing line $J$ through $x\in A_0$ sees two columns of $AB$, each side supplies exactly one and no other row. Take $H$ above. The column from $B$ is outside $H$. Comparison of $H,B$ gives
\[
 \delta(\hull{HB})\le\delta(A)+1+\delta(B)-\delta(A_0)-2 ,
\]
since $H\cap B$ contains $A_0$. This contradicts weakness of $\hull{AB}$.

\Needspace{7\baselineskip}\pdfbookmark[1]{8. A relative estimate at one row}{IIsec8}
\head{8. A relative estimate at one row}
Let $V\wk N$, let $x$ be an old row and let $T$ consist of $t>0$ new lines through $x$. For a fresh column put $b_y=1$ if an old line on it contains $x$, zero otherwise. Let $d_y$ count its lines in $T$, and put $c=\sum_{y\in V}d_y$. We claim
\begin{equation}\label{relative}
                 2c+\sum_{y\notin V}g(d_y+b_y)\le3t,
\end{equation}
strictly for strong $V$.

Apply Section 5. Any missing row $z$ sees at most one old line $J$. Among its lines in $T$ no two can share a column since they share $x,z$. At most one can meet $J$ in a column by (F) at $z$ (two different meetings require distinct columns). Thus there is at most one initial pair at $z$ to disregard. Using $p^*$ we obtain the initial bound with \emph{no} charges.

Let $T'$ be the $t'$ lines seeing a second old row. Initial line costs total at most $3t-2c-2t'$. For a newly forced column write $d=d_y$.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item With no old line, only $x$ can repeat. The decrease is at least $3d-4-(d-1)=g(d)$.
\item With an old line through $x$ it is at least $3d-1-d=g(d+1)$.
\item With an old line missing $x$, let $m$ count the new lines there sharing another old row with that line. They lie in $T'$. The decrease is at least $2d-1-m$, allowing $d-1$ repeats of $x$. This is nonnegative and covers $g(d)$ up to a deficit at most $(m-2)_+$.
\end{enumerate}
Test just $T'$ over $V$ in the same way. Each line costs at most one. Each column of the third kind with $m\ge3$ still has degree at least $m$ among these lines and gives decrease at least $m-1$. Thus $\sum(m-2)_+\le t'$, covering the deficits. Weakness or strength in the original test gives \eqref{relative}.

\Needspace{7\baselineskip}\pdfbookmark[1]{9. The relative degree bound}{IIsec9}
\head{9. The relative degree bound}
\begin{lem}\label{core}
For $V\st N$ in a preliminary diagram, protect all lines and columns of $V$. All remaining vertices of $I_Y$ can be removed by successive deletions of vertices of current degree at most two.
\end{lem}
\begin{proof}
Run this procedure to exhaustion. Write $T$ for the surviving new lines, $Z$ for the surviving new columns. A fresh column sees at most one old line. Thus if anything new survives then $T$ is nonempty. Assume this and call the final graph $C$. Each new vertex in $C$ has degree at least three.

Test $T$ over $V$ by Section 5, with no omissions and potential $p$. The initial new columns are $Z$ and some columns on exactly two lines of $VT$. Run the ordinary closure procedure. In the deletion argument of Section 3 protect the whole graph $C$. This is legitimate since the final graph of the closure procedure is a subgraph of the ambient incidence graph containing $C$. A deletion order down to $C$ restricts to it, and low-degree vertices can be deleted in any order since degrees only decrease.

The later charges are paid by Section 4. The only initial charges outside $C$ are on the two-line columns. Each of those costs at most $-1$. It remains to bound the residual potentials of inserted rows on $C$, where each row still uses only its lines present at insertion. We show that even including these potentials the increment is at most zero.

\subhead{Assignment of incidences}
By (S) assign each incidence of $C$ to one of its endpoints so that each vertex receives at most two. Indeed take an ordinary deletion order without protecting $V$ and assign each incidence to the earlier deleted endpoint.

For each $J\in T$ let $r_J$ be its number of old rows and $q_J=5-2r_J\ge1$. Work in units of one third of predimension. The line needs $3q_J$ units. From its incidences in $C$ take $q_J$ units apiece, leaving $(\deg_C J-3)q_J$ for row costs. Old lines need zero units and have zero allowance.

\subhead{Paying for the residual rows}
For each new line disregard three incidences, including all assigned to the line and its possible one old column. On an old line disregard those assigned to the line. In \eqref{weighted}, for each row and line the positive part is at most the number of active incidences still counted there. Thus it suffices to pay one unit per such occurrence. The remaining incidences are assigned to their columns, at most two per column.

At a column of degree $d$ in $C$ an incidence occurs actively for at most $d-1$ inserted rows, by the intersection rule with the other lines there. For a new line use up to $q_J$ units at each nondisregarded incidence from its allowance. Thus the extra demand at that incidence is at most $(d-1-q_J)_+$. An old line can need all $d-1$.

\subhead{Old columns}
An old column uses no new-line occurrences since those were disregarded there. An inserted row is on at most one old line, so each active old incidence at that row needs a new line at the column. A new line can share different rows with different old lines. At most two old incidences are still counted, so each new line accounts for at most two occurrences. Its old-column reduction gives $3(3-r_J)-q_J=4-r_J\ge3$ spare units after its basic payment. This suffices.

\subhead{New columns}
Take $y\in Z$, of degree $d\ge3$ in $C$, with $a=0,1$ old lines and $j=d-a$ new ones. Put $R_0=\sum r_J$ on the new lines here, $w=2j-R_0$. Let $c$ count distinct old rows on those new lines, omitting rows on the old line at $y$ if present. There are exactly $R_0-c$ repeats of old rows. Thus the units available after the basic payments are at least
\[
 3(3d-4-R_0+c)-(5j-2R_0)
             =2d-12+7a+w+3c .
\]

\subhead{Checking the available units}
For $a=1$, all incidences assigned to this column need at most
\[
                    (d-1)+(d-2)=2d-3
\]
extra units in total. It suffices that $w+3c\ge2$. If $c=0$, each new line has at most one old row since it shares this column with the old line, so $w\ge d-1$.

When $a=0$ the demands total at most $2d-4$, so $w+3c\ge8$ suffices. This holds when $c\ge3$. If $c=2$, at most one line has both rows and $w\ge d-1\ge2$. If $c=1$, then $w\ge d$ and we are done for $d\ge5$. At $d=3,4$ every $q_J\ge3$, so there is no extra demand and $2d-12+w+3c\ge3d-9\ge0$. Finally $c=0$ gives $w=2d$, enough except at $d=3$, where supply and demand after basic payments are both zero.

This proves the claimed bound on the hull, contradicting $V\st N$.
\end{proof}

\subhead{Consequence for gluing}
Suppose $D=NB$ with $V=N\cap B\st N$, the two pieces preliminary, and no crossing incidences. There may be additional crossing edges. First delete all lines and columns of $N\setminus V$ using Lemma~\ref{core}. Degrees at these vertices are unchanged by attaching $B$. Now use (S) in $B$. Thus $D$ satisfies (S), with no assumption of closedness of $V$ in $B$.

The two assignments in this proof have distinct purposes. The relative deletion pays for steps after the initial test. The ordinary deletion inside the protected graph supplies the assignment with two incidences per vertex. The latter is available even if all new vertices are blocked from relative deletion.

\Needspace{7\baselineskip}\pdfbookmark[1]{10. Gluing the row conditions}{IIsec10}
\head{10. Gluing the row conditions}
Continue with $N,B,V$ as above. Assume the intersection rule in $D$. Assume no pair of lines of one side gains a common column from the opposite difference. Fix a row $x$ in $V$. Assume each line through $x$ in $B\setminus V$ sees at most one column of $V$ and, if it sees one, no other row of $V$. For (F) assume also that two lines of $V$ without a common column cannot gain a common row in $B\setminus V$.

\subhead{The small exclusions at $x$}
A triangle using both differences must use a line on each and one in $V$, since each outside line has at most one column of $V$. Its line on the $N$ side has an old column and meets the line in $V$ in a fresh column, contradicting Section 5.

For (F), call $J$ the center and $H_1,H_2$ the arms, sharing a second row $z$. The arms have no common column. If the three lines are in one piece a new violation is impossible by the hypotheses and closedness in $N$. If the arms are in opposite differences then $z\in V$. The arm in $N\setminus V$ has two old rows. Its connection to the center cannot use an old column by closure or a fresh one with an old center by Section 5. If the center is also in $N\setminus V$, its connection to the opposite arm gives that arm an old column as well as $x,z$, contrary to hypothesis.

If the arms are not in opposite differences, the center is on one side and an arm on the other. Both arms cannot be opposite the center since its two connecting columns would be old. The other arm lies in $V$. A center in $N\setminus V$ is excluded by the singleton test as for triangles. For a center in $B\setminus V$ the new arm in $N$ has an old column and shares $z$ with the arm in $V$. If $z$ is old this contradicts closure, otherwise it contradicts the extra row decrease in the singleton test.

\subhead{Small values of $G$}
On one through six lines through $x$, upper bounds are respectively
\[
                          0,\ 1,\ 3,\ 5,\ 7,\ 9 .
\]
If all active columns have degree two use the triangle-free bound. Otherwise take a largest block of $d\ge3$ lines on a column. Each remaining line links to at most one block member by (T). For $n\le3$ remaining lines, if the links to the block use separate columns they add at most $n$ plus the internal bound on those $n$ lines. If two use the same column, their joint contribution is three and the third can link to at most one of them by a different column. If three use the same column they add five in total. Together with $2d-3$ these give the list. At three or four lines the maximum requires all lines on one column (for $d=3,n=1$ the bound is four).

\subhead{The weighted estimate in the union}
For a test of size $t\ge7$ write $b$ for the number of lines in $B$ (including $V$), $n=t-b$ for the number in $N\setminus V$, and $p$ for the number in $B\setminus V$. Assume $n,p>0$.

Starting with the $b$ lines, the increase in $G$ is at most $3n-1$ by \eqref{relative}. Indeed an old column adds at most twice its new degree and a fresh one on the $N$ side sees at most one old line. Each old column touched by the $n$ lines with old test degree at most one saves at least one further unit, by the definition of $g$. This proves (G) whenever $G_B\le3b-8$, in particular for $b\ge5$.

Starting instead on the $N$ side with $t-p$ lines, adding $p\le2$ lines increases $G$ by at most $2p+\binom p2$, since each sees at most one old column. This suffices since $t-p\ge5$ and $G_N\le3(t-p)-8$.

Thus $3\le p\le b\le4$. When $b=4$ the only outstanding case has $G_B=5$, the four on one column. If this column is old, the $p$ lines add at most $2p$ over $N$, enough since $t-p\ge3$ and $G_N\le3(t-p)-6$. If fresh, at most one of the four is in $V$, and any old column touched by the $n$ lines saves the needed unit. With no such column the increase over $N$ is just five, again enough.

Finally $p=b=3$, $n\ge4$. If $G_B=3$ from a common old column, use the same reverse estimate. Otherwise every old column has test degree at most one among the three, except possibly when $G_B=2$ from a path. For $G_B=2$ we need one saving and for $G_B=3$ two. If an old column has degree two among the three, its increase over $N$ is at most four, and the third line can contribute through at most one other old column and one fresh pair. Thus the increase over $N$ is at most seven, enough since $G_N\le 3n-7$. With all old degrees at most one, two distinct touched old columns suffice. With fewer, the increase over $N$ is at most $G_B+2$, also enough.

\Needspace{7\baselineskip}\pdfbookmark[1]{11. Dimension and two-piece amalgamation}{IIsec11}
\head{11. Dimension and two-piece amalgamation}
\subhead{Why weak sets suffice}
In a finite preliminary diagram $D$ let $d(S)$ be the minimum of $\delta$ over closed supersets of $S$. Every minimizer is weak. Comparison shows that intersections and hulls of unions of minimizers for the same set are minimizers. Write $\cl(S)$ for the largest one. It is strong. Every strong superset contains it, since otherwise comparison with that superset would strictly lower the value on their intersection. Thus strong embeddings preserve both dimension and closure.

If $C\wk A\wk D$, take a minimizer $Z$ for $C$ in $D$. Comparing $Z$ with $A$ gives
\[
                 \delta(Z)\ge\delta(Z\cap A)\ge\delta(C).
\]
Hence weak inclusions compose. For two strong inclusions every such minimizer must be $C$, giving strong transitivity. On minimizers for two arbitrary sets comparison gives
\[
                     d(UV)+d(U\cap V)\le d(U)+d(V).
\]
Also $z\in\cl(S)$ exactly when $d(Sz)=d(S)$. In particular $d(S)\le5|S|$ by submodularity and the closed singleton bound.

\subhead{Two strong pieces}
Let $A\st B_1,B_2$ in $\K$ with intersection $A$. Take their union $D$ without crossing incidences, allowing any crossing edges supported by lines of $A$.

Both pieces are closed since each element of the other difference can meet the piece by incidences only in $A$. A pair of lines from one piece cannot gain a common point from the other difference, by closedness of $A$. Lines in opposite differences share points only in $A$, where each sees at most one column and, if there is a column, at most one row adjacent to it. Thus the intersection rule holds. Sections 9--10 give (S) and the row conditions at shared rows. At a row outside the overlap all the lines and their common points are on its own side.

Each crossing edge cancels against exactly one flag. Thus for $S\subseteq B_2\setminus A$ we have $\delta(S/B_1)=\delta(S/A)$. If $B_1 S$ is closed then so is $AS$ by intersection. Hence $B_1\st D$, and similarly $B_2\st D$.

\subhead{Growth}
In any preliminary diagram covered by at most three strong members of $\K$, it suffices to prove growth on nonempty weak sets. Indeed a closed set can be enlarged to a minimizer and the growth function is nondecreasing. For a weak $W$ contained in no piece choose a piece $B$ with largest trace $W'=W\cap B$. Comparison with $B$ and strength give
\[
 \delta(W)\ge\delta(W')+\delta(\hull{WB}/B)\ge\delta(W')+1.
\]
Now $|W|\le3|W'|$ proves growth. This finishes the two-piece construction.

\Needspace{7\baselineskip}\pdfbookmark[1]{12. Three independent pairs}{IIsec12}
\head{12. Three independent pairs}
\subhead{Independent pairs}
Suppose two strong subsets $A_i,A_j$ meet in a strong set $A_0$ and $d(A_iA_j)=d(A_i)+d(A_j)-d(A_0)$. Then comparison gives
\[
 d(A_iA_j)\le\delta(\hull{A_iA_j})\le\delta(A_iA_j)
              \le\delta(A_i)+\delta(A_j)-\delta(A_0).
\]
All inequalities are equalities. Thus the raw union is a two-piece construction as above and its hull is weak of the same value. This does not require the raw union to be closed in its ambient diagram.

\begin{prp}\label{three}
Let $A_1,A_2,A_3$ be strong extensions of $A_0$ pairwise disjoint over $A_0$. Let $B_{ij}\in\K$ contain $A_i,A_j$ strongly, for $1\le i<j\le3$. The three faces meet exactly in their prescribed common vertex structures. Suppose each $V_{ij}=A_iA_j$ is a two-piece union as in Section 11 over $A_0$. In its face suppose
\[
   H_{ij}=\hull{V_{ij}}\wk B_{ij},\qquad
   \delta(V_{ij})=\delta(H_{ij}).
\]
Then the union $D$ with exactly the relations of the three faces belongs to $\K$ and each face is strong. If also $\delta(B_{ij})=\delta(H_{ij})$ for all three faces, then
\[
                 \delta(D)=\sum_{i=1}^3\delta(A_i)-2\delta(A_0).
\]
\end{prp}

\noindent\emph{Proof.} Form $N=B_{12}B_{13}$ by Section 11 over $A_1$, adding just the crossing edges prescribed by $V_{23}$. These have support in $A_0$. Both faces are strong in $N$. Write $V=V_{23}$. It is closed in $N$. A point or line outside $A_1$ meets $V$ by incidences only on its own side where the corresponding $A_i$ is closed. An element of $A_1\setminus A_0$ has no incidences into the other differences of the vertex structures, and $A_0$ is closed in $A_1$.

For weak $W\supseteq V$ in $N$, put $Q=\hull{WB_{12}}$ there. Then
\begin{align*}
 \delta(W)&\ge\delta(W\cap B_{12})+\delta(Q/B_{12})\\
 &=\delta(W\cap B_{12})+\delta((Q\cap B_{13})/A_1)\\
 &\ge\delta(A_2)+\delta(H_{13})-\delta(A_1)=\delta(V).
\end{align*}
Use comparison, the two-piece increment identity, and then $A_2\st B_{12}$ and $H_{13}\wk B_{13}$. The closed intersection $Q\cap B_{13}$ contains $V_{13}$ and hence $H_{13}$. It suffices to test a minimizer for $V$. 
In fact $V\st N$. If equality holds then $W\cap B_{12}=A_2$ by strength. By symmetry $W\cap B_{13}=A_3$, so $W=V$. Apply this to a largest minimizer.

\subhead{Verifying the last gluing}
Write $B=B_{23}$. There are no crossing relations in $D=NB$ over $V$. Sections 6--7 in $B$ give all the union equality conclusions for $V$. Thus no new column occurs on two lines of $V$ on either side. The intersection rule holds. A pair in $V$ has its common points in $B$ by closedness in $N$. Any other pair in one piece cannot gain a common point from the other difference. A pair in opposite differences meets only in $V$, where the line from $N$ sees at most one column and, if so, at most one row adjacent to it. Section 9 gives (S).

For the row conditions the choice of last face is arbitrary. A row outside $A_0$ can be put in $N\setminus V$ by this choice. Its incident lines are in $N$ and gain no common columns. For (F) the arms cannot gain a second row, since in any violation they have no common column, and Section 6 applies when both are in $V$.

Let $x\in A_0$. A line $J\in B\setminus V$ through $x$ sees at most one column of $V$ by Section 7. If it sees such a column $y$, say in $A_2$, and a second old row $z$, then $z\in A_3\setminus A_2$ by closure. Also $y\notin A_3$ and no further old row is possible. If $zRy$ fails, $J$ is forced at the start of the ordinary procedure and its decrease strictly exceeds $u-1$ since $r=2$ and a flag is missing. Indeed there are no initial four-row lines or newly forced columns on two old lines by equality, and no row is added before this forced line. This contradicts equality by Section 4. If $zRy$ holds it is supported in $A_0$. Then $J$ sees two rows of $A_3$ and shares a fresh column with an $A_3$ line, contrary to Section 5. This gives exactly the remaining hypothesis of Section 10, proving all the restrictions.

The face $B$ is closed in $D$ since $V$ is closed in $N$. For any closed $W\supseteq B$ its trace on $N$ is closed there, and $\delta(W/B)=\delta((W\cap N)/V)$. Hence $B\st D$. Permuting the faces gives strength for all three. Growth follows by Section 11. For the displayed total value use $\delta(D)=\delta(N)+\delta(B)-\delta(V)$.
\hfill$\square$

\Needspace{7\baselineskip}\pdfbookmark[1]{13. The generic structure}{IIsec13}
\head{13. The generic structure}
\subhead{Finite closures and countable categoricity}
Construct a countable union $M$ of finite strong stages meeting every request for a finite strong extension over a finite strong substructure. This is possible by Section 11, with joint embedding over the empty set. Back-and-forth gives homogeneity for finite strong substructures. Hulls of subsets of a stage are unchanged later by closedness. The minimizer closure and dimension are unchanged by strength. Thus they are intrinsic in $M$. More explicitly, a finite strong stage is closed in the union, and any finite closed test is already present and closed in a sufficiently large stage.

For $|S|=n>0$ we have
\[
       1+\lfloor\log_3|\cl(S)|\rfloor
            \ \le\ \delta(\cl(S))=d(S)\ \le\ 5n.
\]
Thus each arity has finitely many isomorphism types of marked closures, and each determines the orbit. This proves countable categoricity. In particular the dimension of finite tuples and membership in their closures are definable at each arity. We have $\cl(S)=\acl(S)$ on real sorts. The inclusion into algebraic closure follows from invariance and finiteness. An element outside the closure has arbitrarily many copies over it by strong amalgamation and the extension property.

These facts hold in a monster of $\mathrm{Th}(M)$. One may check them in a countable elementary submodel containing the finite parameters. A finite strong set there remains strong, since failure of closedness or a finite closed test witnessing failure of strength is first-order expressible for the given finite diagram. All finite sets have finite strong supersets.

\Needspace{7\baselineskip}\pdfbookmark[1]{14. Simplicity}{IIsec14}
\head{14. Simplicity}
For finite tuples write $d(a/c)=d(ac)-d(c)$. For sets put
\[
 d(a/C)=\min_{c\subseteq_{\rm fin}C} d(a/c),\qquad
 a\ind_C B\quad\Longleftrightarrow\quad d(a/BC)=d(a/C).
\]
Extend on the left by finite character. We verify the Kim--Pillay criterion \cite[Theorem 4.2]{KP}, in the form recalled in \cite[Fact 4.1]{FM}.

Conditional dimension decreases weakly with the base by submodularity. Taking a common finite witness to the minima gives
\[
                   d(ab/C)=d(a/C)+d(b/Ca).
\]
This proves symmetry, monotonicity, base monotonicity and transitivity. Invariance, finite character and finite local character for finite tuples follow from the definition. Conditional dimension zero is precisely algebraicity.

For extension over finite $C$ use the two-piece strong amalgam of $\cl(Ca)$ and $\cl(CB)$ over $\cl(C)$, first for finite $a,B$. The dimension of the union is the sum minus the base value. For general $C,B$, require $\tp(a/C)$ and $d(x/bc)\ge d(a/C)$ for each finite $b,c$ from $B,C$. A finite fragment is realized using a finite part of $C$ containing its parameters and attaining the minimum. Compactness proves extension, and taking finite subtuples handles arbitrary small left sides.

\subhead{The independent faces}
Let $A_i,A_j$ be finite strong sets independent over a common strong $A_0$. By submodularity and strength $A_i\cap A_j=A_0$. In the strong face $B_{ij}=\cl(A_i A_j)$, we have
\[
\begin{aligned}
 d(A_iA_j)&\le \delta(\hull{A_i A_j})\le \delta(A_iA_j)\\
           &\le \delta(A_i)+\delta(A_j)-\delta(A_0)=d(A_iA_j).
\end{aligned}
\]
Thus the hull is weak and has the same value as the face. Equality in Section 7 says exactly that the raw union has no crossing incidences and all its crossing edges have support in the base. These are the hypotheses of Proposition~\ref{three}.

\subhead{Independence amalgamation}
Let $C$ be finite strong, $a\equiv_C a'$, $a\ind_C b$, $a'\ind_C c$ and $b\ind_C c$. Take $A_0=C$, $A_1=\cl(Ca)$, $A_2=\cl(Cb)$, $A_3=\cl(Cc)$. Identify $\cl(Ca')$ with $A_1$ over $C$ by a map carrying $a'$ to $a$. Use disjoint copies of the three faces
\[
                      \cl(Cab),\quad \cl(Ca'c),\quad\cl(Cbc)
\]
with just the prescribed overlaps. Closing sets preserves the dimension equalities. Proposition~\ref{three} gives a strong realization over the last face, so the new $a^*$ has both required types. The union is algebraic over $Ca^*bc$ because each face is algebraic over its two vertices. Subtracting the last face value from the total gives
\[
             d(a^*/Cbc)=\delta(A_1)-\delta(C)=d(a/C).
\]
For a model base, reduce a finite fragment to a finite strong subset of the model containing the named parameters and attaining the dimensions over the model of the tuples and pairs in the hypotheses. Take the real algebraic closure of the finite witnesses inside the model. The finite result gives the lower bounds on dimension over all smaller sets in the fragment, and compactness finishes the proof over models.

Thus the theory is simple and $\ind$ is nonforking. Finite local character gives supersimplicity. Every forking extension lowers dimension, so $\SU(a/C)\le d(a/C)$ for real tuples over real sets. Imaginary parameters do not change this bound. For a forking extension through imaginaries take real representatives independent of the tuple over the new base. This preserves the rank of the extension and still gives a real forking extension of the original type.

\subhead{The two point ranks}
Consider an edge star with no lines, center of weight $w\in\{3,4\}$ and $w-1$ leaves of the other color. It belongs to $\K$ by direct counting. Every subset of leaves is strong, as is every substar containing the center. In a strong copy, for the center $v$ and successive leaves $v_i$,
\[
                   d(v/v_1\cdots v_i)=w-i\quad(0\le i<w).
\]
These drops and then naming $v$ give $\SU(v)=w$ and show that each displayed dimension is also the SU-rank.

\Needspace{7\baselineskip}\pdfbookmark[1]{15. The witnessing pair}{IIsec15}
\head{15. The witnessing pair}
As in \cite[Lemma 7.1 and Proposition 7.2]{AI}, put any finite bipartite graph on a single line $\ell$, with all vertices incident. Include no other elements at first. A closed set containing $\ell$ and $p$ points has value $5+p$. Without $\ell$ it has at most two rows and no column, or one column with at most one row adjacent to it. Growth follows, and all other conditions are immediate.

In a strong copy each individual point is strong. For a row $a$ and column $b$, an edge pair is strong of value $3+4-1=6$. A nonedge pair has strong closure $ab\ell$ of value seven. Thus the pair forks exactly at edges. The strong edge is isomorphic to the center with its first leaf in either star above. In particular $\SU(a/b)=2$. By homogeneity exactly one edge type and one nonedge type occur in these patterns, uniformly over all graphs. Every forking witness at an edge is false on the nonedge type, so it codes every finite bipartite graph. The forking pair type is isolated by categoricity and its isolating formula forks, since it implies any forking formula in the type. This proves the based failure at $(3,4)$.

\subhead{The same diagram gives ordinary failure at $(3,1)$}
Extend every grid by a separate line $M_b$ incident only with each column $b$. The column incidence graph is a forest and the row conditions are unchanged. The trace of any closed set on the original grid is closed. An included extra line costs two if its column is present and five otherwise. This proves growth, including the case of empty trace. For instance for $h$ extra lines and a nonempty old trace of value $d$ we use $3^d+h<3^{d+2h}$ when $h>0$.

Write $M=M_b$. The singleton $M$ is strong of value five, since any extension meeting the old grid costs at least $4+2$ when $b$ is present, and more than five if $b$ is absent. The pair $bM$ is closed and strong of value six, by strength of $b$ in the original grid. For each row $a$, the old closure of $ab$ together with $M$ is closed, and strong since the extra cost of $M$ is already at its minimum. Its value is eight on an edge and nine on a nonedge. In these small strong diagrams $d(aM)=8$. Indeed $aM$ is closed of value eight. Adding only $b$ gives eight when permitted, adding just $\ell$ forces $b$ by the two-line rule, and the full diagram costs at least eight. Thus
\[
\begin{array}{c|ccccc}
 &d(M)&d(bM)&d(aM)&d(abM)&d(a/bM)\\ \hline
 aRb&5&6&8&8&2\\
 \neg aRb&5&6&8&9&3
\end{array}
\]
The original point and pair subdiagrams remain strong since each added line costs at least two. In particular $a\ind M$, $\SU(a/M)=3$, $\SU(b/M)=1$, and $a$ forks with $b$ over $M$ precisely on edges.

The two marked closures of $(a,b,M_b)$ give fixed complete types, independent of grid size. A witness at an edge must be false at the other type since the columns $(b,M_b)$ have the same type. Hence it has IP for the partition $x$ versus $(y,z)$, with $z$ varying together with $y$. This proves Theorem~\ref{cats}. \hfill$\square$
\division{III}{A counterexample with a limit of types}{square}
\begin{thm}\label{sqthm}
There is a supersimple theory of finite rank in a finite many-sorted language with real singletons $x,y$ of SU-rank three over the empty set, of joint rank five, such that every stable formula in $\tp(x,y)$ holds at some independent pair of the same marginal types. The same theory witnesses ordinary failure at ranks $(3,1)$ over a singleton.
\end{thm}

We again use the independence criterion of \cite[Theorem 4.2]{KP} as in \cite[Fact 4.1]{FM}, now with a color sort. The new feature is a sequence of pair types
\[
                p_0, q_0, p_1, q_1, p_2, q_2,\ldots
\]
of rank five. Each consecutive pair codes all finite bipartite graphs. A stable formula is therefore constant on this sequence. Yet $p_i$ tends to a type of rank six. The change in rank at the limit need not occur between two directions of a single indiscernible sequence.

\subhead{How the limit arises}
A pair in $p_i$ has one common center with color $i$. A pair in $q_i$ has two common centers of colors $i,i+1$. Colors live in successor chains with just one named origin. The limit color generates an extra chain and contributes one to dimension.

There are two numerical constraints. A single center joining a pair changes the cost by $3-2\cdot 2=-1$. A second such center must change the cost by zero in order that the two types on either side of a transition have equal rank. This accounts for the contribution $+1$ of the resulting square in Section 1.

A fixed bound on the size of the closure in terms of its dimension risks detecting the named chain by a first-order test. We use a growth condition involving the length of the finite pieces of chain used to certify the dimension. It allows an infinite algebraic closure. The main model-theoretic step is the lifting argument in Sections 9--11.

\subhead{Proof outline}
Sections 1--5 treat the graph geometry and the finite amalgamations. Sections 6--8 give the dimension on infinite diagrams and the generic. Sections 9--12 establish homogeneity for algebraic closures and simplicity. Section 13 computes the ranks and proves the assertion.

\Needspace{7\baselineskip}\pdfbookmark[1]{1. Diagrams and two kinds of cost}{IIIsec1}
\head{1. Diagrams and two kinds of cost}
There are sorts $X,Y$ of points, a sort $L$ of centers and a sort $I$ of colors. On $I$ take a permutation $S$ without finite cycles, its inverse, and a constant $0$. A function $f:L\to I$ gives the color. The graph is bipartite between points and centers, using a relation for each sort of point. A chain means an orbit of $S$. The chain of $0$ is standard.

Subdiagrams always include the standard chain and all chains they meet, in particular those of their centers. We allow spare chains. A finite diagram has finitely many graph vertices and chains, and is finitely generated in this language. Diagrams use induced relations. Write $v,e,s$ for the numbers of graph vertices, edges and unoriented squares (four-cycles). When a vertex subset is written as a diagram we include its generated colors. Intersections of diagrams retain all common chains, including chains that no center of the intersection requires. Put
\[
     g=3v-2e+s,\qquad \delta=g+k,
\]
where $k$ counts the nonstandard chains present. The empty generated diagram thus has the standard chain only, with cost zero. On a single line the two point contributions are $3-2=4-3=1$, and the last two terms cancel. Thus a row and a column together with the line cost $5+1+1=7$, exactly their independent rank. An edge without the line costs six. The work below is to ensure that putting arbitrarily many such choices on the same line does not lower these ranks.

We write $AB$ for union, $\delta(B/A)=\delta(AB)-\delta(A)$.

\subhead{Graph conditions}
\begin{enumerate}
\item Each square has one point of each sort and two centers of consecutive colors, in either order.
\item The graph is 4-degenerate, i.e., every finite nonempty subgraph has a vertex of degree at most four.
\item Forbid any finite nonempty subgraph of minimum degree at least four whose edges form one class under the equivalence generated by belonging to a common square \emph{in that subgraph}.
\end{enumerate}
Any two distinct vertices have at most two common neighbors. Three common neighbors would require three pairwise consecutive colors or three pairwise opposite point sorts. At a vertex $z$ the link on its neighbors joins a pair when they make a square with $z$. This is a simple bipartite graph, by point sort or by parity along each chain. On $r$ neighbors there are at most $\lfloor r^2/4\rfloor$ link edges.

A diagram is closed in another if every outside graph vertex sees at most one of its vertices. Write $\hull U$ for the least closed subdiagram containing $U$. During hull formation add just the required vertices and their chains. Closedness is transitive and preserved by intersections.

\Needspace{7\baselineskip}\pdfbookmark[1]{2. Growth and hulls}{IIIsec2}
\head{2. Growth and hulls}
For each nonempty closed graph part $W$, take any finite set $P$ of colors including $0$ and all colors of centers in $W$. Count components of the induced successor graph on $P$, omitting the component of $0$, to get $k_P$. Require
\[
  g(W)+k(W)\ge1,\qquad
  \boxed{\quad v(W)<3^{g(W)+k_P}\sqrt{1+v(W)+|P|}.\quad}       \tag{G}
\]
Here $k(W)$ uses only the chains needed by the graph. The condition on $P$ quantifies over colors in the ambient diagram. Entirely spare chains can be discarded from $P$ since that reduces or preserves the right side. In particular these conditions pass to closed subdiagrams. Write $\rho(W,P)=g(W)+k_P$. Always $\rho(W,P)\ge g(W)+k(W)$ since a finite path can certify membership in a chain but can miss a long connection. Write $\K$ for the finite diagrams satisfying the graph conditions and (G). We use (G) also for finite closed parts of infinite diagrams.

\subhead{The hull procedure}
In a finite ambient graph fix an ordering with at most four later neighbors per vertex. Starting with a given set, insert an eligible vertex (at least two neighbors present) latest in this ordering. After becoming eligible it can gain only later neighbors before insertion. If initially every outside vertex sees at most two, the number $r$ seen at each insertion is between two and six. Thus
\[
       \Delta g\le3-2r+\lfloor r^2/4\rfloor\le0 .
\]
If a new chain is added, it costs one and no square can be completed, so $\Delta\delta\le0$. The same argument works for finite $P$, adjoining just the color of the new center when necessary. A square gives a neighbor of this color in $P$, so $g+k_P$ cannot increase either.

Consequently (G) holds on any graph part with every outside vertex seeing at most two. Indeed apply it at the end of the procedure. The ratio $v/\sqrt{1+v+|P|}$ increases when $v$ increases by one and $|P|$ by at most one. This also applies inside a finite closed hull in an infinite graph.

\subhead{A uniform bound for the forced hull}
Starting from $n$ vertices there are at most $2\binom n2$ initially eligible vertices and each sees at most $n+4$ at insertion. All later eligibilities obey the previous estimate. Start with at most $n+1$ colors. For example the final exponent is bounded by
\[
 C(n)=4n+\binom n2^2+2\binom n2 \big(4+(n+4)^2\big).
\]
Here the initial squares are bounded by the number of pairs of opposite vertex pairs. The initially eligible insertions are bounded individually by $4+(n+4)^2$, and every other insertion is nonpositive. At the end $|P|\le v+1$. Thus $v^2<3^{2C(n)}(2v+2)$ when $v>0$, and we can use $H(n)=4\cdot3^{2C(n)}$ as a bound on $v$. This bound concerns the forced hull only.

\Needspace{7\baselineskip}\pdfbookmark[1]{3. Comparison of closed pieces}{IIIsec3}
\head{3. Comparison of closed pieces}
Call a closed $A$ weak ($A\wk D$) if $\delta(B/A)\ge0$ for every finite closed $B$ properly containing $A$ in $D$, and strong ($A\st D$) if the inequalities are strict. Here $A$ is finite. Use the following estimate for any finite closed $A,B$ in an ambient diagram with finite hulls.
\begin{equation}\label{compare}
  \delta(\hull{AB})\le\delta(AB)
        \le\delta(A)+\delta(B)-\delta(A\cap B).
\end{equation}
The first inequality follows from Section 2 since each outside vertex sees at most one neighbor in each closed piece. The edges crossing between the differences form a matching by closedness. A square in the union not contained in a piece has two opposite crossing edges. Indeed an opposite pair in a closed piece forces both other vertices into it, ruling out any square with vertices in the intersection and in both differences.

Make an auxiliary graph on the matching edges by joining those on a common square. It is 2-degenerate. Otherwise take a connected subgraph of minimum degree three. Its matching edges and the two side edges from each of its squares give a subgraph of minimum degree four, with all edges connected through squares. This violates condition 3. Hence there are strictly fewer than twice as many crossing squares as crossing edges whenever the matching is nonempty. Chain counts are modular. This proves \eqref{compare}, with strict second inequality for any crossing edge.

\subhead{Dimension}
For a finite diagram $U$ inside $D$ put $d(U)=\min\delta(B)$ over finite closed supersets. Existence follows from (G) and finite hulls. Write $d$ of a tuple for $d$ of the subdiagram it generates. Every minimizer is weak. Applying \eqref{compare} to minimizers gives submodularity of $d$ and shows that the hull of two minimizers for the same tuple is a minimizer. In particular
\[
   \cl(U)=\{z:d(Uz)=d(U)\}
\]
is their directed union. A finite weak set realizes its own dimension. A finite strong set equals its closure. In a finite ambient diagram there is a largest minimizer and it is strong.

If $B$ is weak, intersection with $B$ takes any closed test for a subset of $B$ to a test of no greater value by \eqref{compare}. If $B$ is strong the decrease is strict for a test leaving $B$. Thus weak inclusions compose, as do strong ones. Strong embeddings preserve dimension and closure.

\Needspace{7\baselineskip}\pdfbookmark[1]{4. A relative degree estimate}{IIIsec4}
\head{4. A relative degree estimate}
We need to glue a finite $N$ freely to another graph over $V\st N$. We prove the lemma even for a weak base. Call a center old if its chain is present in $V$. All points are allowed in the old graph, along with all old centers.

\begin{lem}\label{peel}
Assume only $V\wk N$. Outside $V$ there is no nonempty set $T$ of old-graph vertices with every vertex of $T$ of degree at least four in $VT$, and each connected component of $T$ meeting $V$ by an edge. In the full graph there is no nonempty outside set of relative minimum degree five.
\end{lem}
\begin{proof}
For the first claim take the largest such $T$ by union, supposing it nonempty. In the full graph enlarge $VT$ by adding missing vertices with at least three neighbors present until none remain. Denote the extra vertices by $W$, and put $Z=TW$, $n=|Z|$. Count the edges and squares in $VZ$ outside the subgraph $V$ by $m,h$ respectively. Let $a$ be the number of edges from $T$ to $V$ and $b=\sum_{z\in T}(\deg_{VT}(z)-4)$. Then
\[
           m\ge 2|T|+(a+b)/2+3|W|.
\]

Take the boundary vectors of the $h$ squares on the $m$ edges over $\mathbb F_2$, dropping edges internal to $V$. Their span has dimension at most $m-n$ by the vertex parity equations at $Z$. These equations are independent because each component reaches $V$. Write $\beta$ for the dimension of the space of dependencies. Thus $h\le m-n+\beta$.

In a dependency, at each outside vertex in the support the selected squares give a nonempty even subgraph of the link. It has at least four vertices. There is no nonempty absolute dependency, since in that case one could take a class of squares joined through common edges, contradicting condition 3. Each such class in a relative dependency must therefore touch $V$, and has old centers. Indeed all its centers have colors in a single chain and some square has an edge internal to $V$ (otherwise it is absolute). Each connected component on outside support vertices has an edge to $V$ because it belongs to a connected class reaching $V$. Thus all outside vertices of the support qualify together for $T$, by maximality. The argument includes vertices of $W$ if they occur in the support and therefore shows that none do.

\subhead{Counting the relative dependencies}
Each square in the support meeting $V$ has either one vertex there or two adjacent ones, by closedness. It has two edges from $V$ to $T$. Form a graph on the $a$ such edges, joining pairs that occur in such a square in some dependency. This is simple. For a common endpoint in $V$ use the common-neighbor bound, and otherwise the square is determined. The map taking a dependency to these selected squares is injective since its kernel is absolute. Its image is in the cycle space by the parity equations at the boundary edges.

A vertex of this graph given by an edge $pz$ with $p\in V$, $z\in T$ has degree at most $\deg_{VT}(z)-2$ if used. Indeed the incident squares give distinct link edges from $p$ at $z$. If every other neighbor were used, bipartiteness would make the link on those neighbors a star, which has no cycle. Each $z$ accounts for at most one boundary edge by closedness. The cycle space dimension, summing edges minus vertices plus one in each nontrivial component, is strictly less than $b/2+a/2$. In detail, if $a'$ boundary edges are used, the auxili\-ary graph on them has at most $a'+b/2$ edges by the degree bound. Its components have at least three vertices, since each edge occurs in an even subgraph of a simple graph. Hence
\[
          \beta\le (a'+b/2)-a'+a'/3\le b/2+a/3<(a+b)/2.
\]
This uses $a>0$, even when $a'=0$. Thus
\[
 \delta(VZ)-\delta(V)\le 2n-m+\beta+|W|<0.
\]
Each new chain is paid for by a vertex of $W$. Finish the forced hull by Section 2, since the remaining vertices see at most two. This contradicts weakness.

\subhead{The full graph}
Take a nonempty relative 5-core $T$ in the full graph, with $p$ points and $l$ centers. Each component reaches $V$ by 4-degeneracy. Add $W$ as before. The preceding support argument gives $\beta=0$, since a relative dependency would give an old relative 4-core reaching $V$. Here $m\ge5\max(p,l)+3|W|$, by counting first on either side of the bipartition. There are at most $l+|W|$ new chains. Hence the increment is at most
\[
             2(p+l)-5\max(p,l)+l\le0 .
\]
Equality would require $p=l$ and no edges to $V$, since the degree sums on both sides would equal the full edge count on $VT$ outside $V$. This is impossible. Finishing the hull gives the same contradiction.
\end{proof}
Only the graph conditions and weakness of $V$ are used in this lemma. In particular the lemma does not require growth on $N$.

\Needspace{7\baselineskip}\pdfbookmark[1]{5. Finite gluing}{IIIsec5}
\head{5. Finite gluing}
Let $N,B$ have common part $V$, with $V\st N$, and take the union without crossing edges or additional identifications of chains. We allow $V$ to be nonclosed in $B$. Every square is in a piece since a vertex of $N\setminus V$ cannot see two in $V$. The single-square restriction therefore holds throughout the union. The full degree condition follows by peeling $N\setminus V$ first by Lemma~\ref{peel}. For condition 3, a forbidden subgraph using both differences would have a sequence of squares sharing edges passing between pieces. It would contain an edge in $V$, so all centers in it are old for $N$. Its vertices in $N\setminus V$ would contradict Lemma~\ref{peel}, since each component reaches $V$. Also $B$ is closed and strong in the union. Every closed test over it has exactly the increment of its trace in $N$ over $V$.

For $V$ strong on both sides this gives free amalgamation, once growth is checked. More generally suppose a finite diagram satisfying the graph conditions is covered by at most three strong members of $\K$. For a closed graph test $R$ and its $P$, take a covering piece $B$ with largest graph trace $R'$. If $R$ leaves $B$, then
\[
 g(R)+k_P\ \ge\ g(R')+k_{P\cap I(B)}+1 .
\]
Indeed the extra colors count at least the extra chains over $B$ and \eqref{compare} with strength gives the gain of one. To spell out the color calculation, if $R$ denotes also the diagram generated by its graph then
\[
 \rho(R,P)-\rho(R',P\cap I(B))\ \ge\
 \delta(R)-\delta(R\cap B)\ \ge\ \delta(\hull{RB}/B).
\]
Each component of $P$ lies entirely inside or entirely outside $I(B)$. The middle expression subtracts all shared chains, including those not generated by vertices of $R'$. The same estimate with true chain counts for $R,R'$ follows since $R'$ uses at most the chains in $R\cap B$. The trace is closed in $B$. Since $v(R)\le3v(R')$, (G) follows. A test contained in a piece already satisfies (G), by dropping any spare colors outside that piece.

\subhead{Independent pairs}
For finite strong $A_i,A_j$ over a common strong $A_0$, independence means $d(A_i A_j)=\delta(A_i)+\delta(A_j)-\delta(A_0)$. Their intersection is $A_0$ by submodularity and strength. By \eqref{compare} there are no crossing edges and their raw union has the same value as its hull, which is weak. Thus the raw union is a free amalgam even when not closed in the ambient diagram.

\Needspace{7\baselineskip}\pdfbookmark[1]{6. Three faces}{IIIsec6}
\head{6. Three faces}
Let $A_i$ ($1\le i\le3$) be finite strong extensions of $A_0$, disjoint over it. Take three members $B_{ij}$ of $\K$ containing $A_i,A_j$ strongly and overlapping exactly on the indicated pieces. Suppose each $V_{ij}=A_i A_j$ is free over $A_0$ with $d_{B_{ij}}(V_{ij})=\delta(V_{ij})$. Then the raw union of the faces belongs to $\K$, with all faces strong.

Indeed put $N=B_{12}B_{13}$, a free amalgam over $A_1$. Then $V=V_{23}$ is closed in $N$. A vertex in $A_1\setminus A_0$ sees only $A_0$ in $V$, and a vertex outside $A_1$ is handled in its own face. For a closed $W$ over $V$ in $N$ put $Q=\hull{WB_{12}}$. Then
\begin{align*}
 \delta(W)&\ge\delta(W\cap B_{12})+\delta(Q/B_{12})\\
 &=\delta(W\cap B_{12})+\delta((Q\cap B_{13})/A_1)\\
 &\ge\delta(A_2)+\delta(V_{13})-\delta(A_1)=\delta(V).
\end{align*}
Use \eqref{compare}, absence of crossing squares, strength of $A_2$ and the hypothesis on $V_{13}$. Equality forces $W\cap B_{12}=A_2$ and symmetrically $W\cap B_{13}=A_3$. Thus $V\st N$.

Apply Section 5 with $B=B_{23}$. The choice of last face was arbitrary. Hence all faces are strong and the covering argument gives growth. If every face has value $\delta(V_{ij})$, the total value is
\[
                   \sum_i\delta(A_i)-2\delta(A_0).
\]
There is also a two-piece version of this computation for independent extension, with total value $\delta(A_1)+\delta(A_2)-\delta(A_0)$.

\subhead{Infinite diagrams}
Call a diagram admissible when the graph conditions hold, forced hulls of finite sets are finite and (G) holds for finite closed graph parts. All the comparison and dimension facts above apply. A directed union of finite weak stages in $\K$ is admissible. Hulls stabilize by closedness, and any finite closed test is already a test at a stage. The stages remain weak.

\Needspace{7\baselineskip}\pdfbookmark[1]{7. Finite traces of algebraic closures}{IIIsec7}
\head{7. Finite traces of algebraic closures}
We use $d$-closed to mean equal to one's dimension closure. For arbitrary sets extend dimension closure by finite character. A finite-dimensional $d$-closed set $K$ is $\cl(c)$ for a finite tuple $c$ of maximum dimension in it. It is graph-closed by the directed union description. It is exhausted by finite weak pieces of value $d(c)$, each containing $c$, by Section 3. It is itself admissible. Every finite tuple in $K$ has the same dimension internally as in the ambient diagram. Indeed it lies inside one of those weak pieces and intersection with that piece does not increase the cost of any closed test. Also a finite weak piece of $K$ is weak in the ambient diagram. It is closed there, and any ambient closed test containing it can first be intersected with one of the exhausting weak pieces containing it.

\begin{lem}\label{trace}
In an admissible diagram let $K=\cl(c)$ and let $W$ be finite weak containing $c$. Then $A=W\cap K$ is finite weak of value $d(c)$ and strong in $W$. There are no crossing edges between $W$ and $K$. The union $WK$ is admissible. For every finite closed $R$ in $WK$, its ambient hull has value at most $\delta(R)$, so $\delta(R)\ge d_{\rm amb}(R)$.
\end{lem}
\begin{proof}
Take a finite weak $J\subseteq K$ containing $A$ and of value $d(c)$. Include a representative of each chain when prescribing finite containment. Comparing $W,J$ gives
\[
 \delta(W)\le\delta(\hull{WJ})\le\delta(W)+d(c)-\delta(A)
                  \le\delta(W).
\]
This proves the claims about $A$ by minimality and the definition of $K$. In particular any proper extension of $A$ inside $W$ adds an element outside $\cl(c)$. It rules out crossing edges as $J$ varies. For any finite closed part of $WK$, an exterior vertex sees at most two because $W,K$ are closed. Section 2 applies in its finite ambient hull, giving growth and a hull value no larger than the part's value. Forced hulls within the union are bounded by the ambient hulls.
\end{proof}

\subhead{A refinement for three pieces}
Let $W$ be finite weak. In a finite closed ambient part containing it, we can order all vertices outside $W$ first with at most four later neighbors, counting those in $W$, by Lemma~\ref{peel}. Order $W$ itself by 4-degeneracy. Hence the hull and growth estimates of Section 2 still work if outside vertices initially see at most three and any seeing three are outside $W$ with a neighbor in $W$. Indeed such a vertex can gain at most three further neighbors before insertion. Apply this in a finite closed ambient part containing the initial vertices and $W$.

\Needspace{7\baselineskip}\pdfbookmark[1]{8. Exhaustion of independent faces}{IIIsec8}
\head{8. Exhaustion of independent faces}
We explain precisely why Section 6 works with finite-dimensional $d$-closed vertices and faces. Let $K\subset A_i$ be such closed sets (equality is also allowed), independent in pairs over $K$, with each face $B_{ij}=\cl(A_i A_j)$ taken in its own admissible ambient diagram. Identify the prescribed vertices and take no further intersections. We show that the raw union is admissible, that the faces are $d$-closed in it, and that the total dimension is the sum of the vertex dimensions minus twice the base dimension.

Choose in each face a finite weak $W=W_{ij}$ containing finite generators of the vertices and base, as well as any prescribed finite data. In each $A_i$ choose finite weak $J_i$ containing the traces of the two incident $W$'s there and generators. In $K$ take finite weak $K'$ containing all traces of the $J_i$ there and generators. Here and throughout these generators are for dimension closure. Weakness for these pieces in their respective ambient diagrams follows since the closed sets are exhausted by ambient weak minimizers. More explicitly a finite closed test over a piece can be intersected with such a minimizer containing the piece, by comparison. Put
\[
                A_i'=J_i K',\qquad U_{ij}=W_{ij} J_i J_j K'.
\]
These are raw unions. There are no crossing edges of $W$ with a vertex or of any of the weak pieces with $K$, by Lemma~\ref{trace}. There are no crossing edges of $A_i,A_j$. To verify this, note first that $A_i\cap A_j=K$ by submodularity, independence and closure. For the $J_i,J_j$ above we have
\[
 d(B_{ij})\le\delta(\hull{J_iJ_j})\le\delta(J_iJ_j)
 \le d(A_i)+d(A_j)-\delta(J_i\cap J_j)\le d(B_{ij}).
\]
In the last step the intersection contains the base generators. Section 3 excludes crossing edges between the differences of $J_i,J_j$. Vary the pieces to obtain the assertion on $A_i,A_j$.

The sets $K',A_i',A_j',W$ are closed in $U_{ij}$. For example vertices of $W$ outside $A_i$ see only its trace in $W$ among $A_i'$, and vertices of $J_j$ outside $A_i$ see only $K'$ there. A vertex in $K'$ sees at most one in $W$ when outside $W$, by ambient closedness. Every edge of $W J_i J_j$ belongs to one of these three pieces. For example edges from $J_i\setminus W$ to $W$ land in $W\cap A_i\subseteq J_i$, and an edge between the two $J$ differences would contradict the preceding display. Each square of $W J_i J_j$ lies in one of those three closed pieces. Otherwise its four edges would be covered by three pieces, forcing one to contain an opposite pair. Adding $K'$ contributes only squares inside $K'$, since an added vertex sees only $K$ in the union and $K$ is closed. All costs therefore combine by inclusion-exclusion. More explicitly, $W\cap J_i=W\cap A_i$ has value $d(A_i)$ by Section 7, so adjoining $J_i$ costs zero. When adjoining $J_j$, its two intersections with $W,J_i$ have values $d(A_j),d(K)$ and the triple intersection is $W\cap K$ of value $d(K)$. This also costs zero. Finally the intersection of $K'$ with $W J_i J_j$ is $(J_i\cap K)(J_j\cap K)$ of value $d(K)$, by the same calculation. Thus
\[
            \delta(A_i')=d(A_i),\qquad \delta(U_{ij})=d(B_{ij}).
\]

\subhead{Checking the finite restrictions}
An exterior vertex sees at most one vertex in each of $W,J_i,J_j,K'$. If it sees a vertex in $K'$ and a distinct vertex in $J_i$, it belongs to $A_i$ by closedness. It cannot then see a third distinct vertex in $J_j$ outside $K$ or in $W$ outside $A_i$ if it lies in $A_i\setminus W$ (use Lemma~\ref{trace}). More explicitly, every neighbor in $W$ of such an exterior vertex belongs to $W\cap A_i\subseteq J_i$ and every neighbor in $J_j$ belongs to $K'$. The same reasoning works for $J_j$. Thus three distinct neighbors require a neighbor in $W$, and there are never four. For a closed test inside $U_{ij}$, vertices of $U_{ij}$ outside the test see at most one. Section 7 gives (G) and $\delta(R)\ge d_{\rm amb}(R)$ for each such test $R$.

It follows that $U_{ij}\in\K$, that $A_i',A_j'$ are strong in it (a proper extension leaves the corresponding $d$-closed vertex), and that $K'$ is strong in each $A_i'$. These pieces belong to $\K$ by closedness. Their traces agree exactly. Independence gives the hypotheses of Section 6 by the same dimension lower bound. Indeed the raw vertex union has value $d(B_{ij})$, the lower bound for a closed test containing the generators of both vertices. The entire $U_{ij}$ achieves this bound. Thus the finite triangle has the claimed total value and strong faces. 

\subhead{Passage to the union}
Taking successively larger choices gives a directed exhaustion. The old raw union need not be closed in a larger stage. For any finite closed test in the full union choose a stage containing it. It is closed there. The graph conditions follow by finite containment, and the uniform hull bound in Section 2 gives finite hulls in the union (every finite sequence of forced additions occurs in a stage). Thus the union is admissible. Each full face is closed by the same finite containment argument. In a stage containing a closed test over face generators, comparison with the strong finite face gives strict increase if the test leaves that face. More generally, for a test containing any given tuple in a face, the trace on the finite face costs at least the original dimension of that tuple by the ambient lower bound. Every finite closed test internal to the full face stays closed in the union. Thus the dimension of each tuple in a face is preserved. For a tuple generating that face, leaving the face strictly increases the cost. For the lower bound on the total dimension, use the calculation below.

\subhead{Total dimension and two pieces}
Let $R$ be a closed test containing the chosen generators of all three vertices in a finite stage. Compare with $U_{23}$ and write $Q=\hull{R U_{23}}$. With $N=U_{12}U_{13}$ as in Section 6,
\[
 \delta(R)\ge d(B_{23})+\delta(Q\cap N)-\delta(A_2'A_3').
\]
The closed test $Q\cap N$ contains all vertex generators. Let $P$ be the hull of $(Q\cap N)U_{12}$ in $N$. Then
\begin{align*}
 \delta(Q\cap N)&\ge \delta(Q\cap U_{12})+\delta((P\cap U_{13})/A_1')\\
 &\ge d(B_{12})+d(B_{13})-d(A_1),
\end{align*}
since both traces contain their two vertex generators. The increment identity here is the free union identity in $N$. Substitution gives the desired total lower bound. The upper bound follows by submodularity over $K$, since the full faces are closed and their internal dimensions are preserved by the test argument. The whole diagram is generated up to dimension closure by the vertex generators.

For the free union of two finite-dimensional $d$-closed diagrams over a common such $K$, use the same argument with $J_1K',J_2K'$ as pieces. They belong to $\K$ by the two-piece hull estimate, with $K'$ strong in each. For a test over both sets of generators compare with the first piece and trace the hull on the second. This gives total dimension $d(A_1)+d(A_2)-d(K)$ with both pieces $d$-closed in the full union.

\subhead{The countable generic}
By Section 5 build a countable union $M$ of finite strong stages realizing every request for a finite strong extension over a finite strong piece. There are countably many requests, using finite representatives for chains. Strong embeddings preserve closure and dimension. Any finite strong subdiagram of $M$ is contained strongly in a stage. We work with $T=\mathrm{Th}(M)$.

All models are admissible. The uniform forced hull bound transfers since any finite list of forced insertions is first-order. The graph conditions and finite-color growth tests transfer as well. Failure of actual positivity is seen using a finite portion of the chains joining labels in the same orbit and joining the standard ones to $0$. Notice that the graph part being closed is a first-order condition. The same observation shows that a finite diagram weak or strong in a model remains so in elementary extensions. In testing for a violation one need not add spare chains to the proposed test. If a proper extension adds only spare chains then it has strictly positive increment anyway. A violation of a relative inequality is witnessed by a finite closed graph and finitely many chain equalities bounding the number of new chains above.

\Needspace{7\baselineskip}\pdfbookmark[1]{9. Algebraicity and finite lifting}{IIIsec9}
\head{9. Algebraicity and finite lifting}
For a finite tuple $c$ write $[c]$ for the subdiagram it generates, including the standard chain. A marked test for $c$ consists of a finite closed graph part $R$ containing its vertices, together with a finite set $P$ of colors containing $0$, its color coordinates and all center colors of $R$. Include the possibility $R=\varnothing$. Its value is $\rho(R,P)$. We have
\[
       d(c)=\min\{\rho(R,P):(R,P)\text{ a marked test for }c\}.
\]
Indeed the value bounds the actual cost of the generated diagram from above. Conversely one can connect each finite set of marks on a common chain by finite successor paths, including the path to $0$ on the standard chain. In a minimizer there are no chains unused by the graph and $c$ apart from the standard one.

Consequently $d(c)\ge h$ is type-definable, uniformly in $c$. A witness to a smaller value uses a finite induced graph, a closedness formula and a finite induced successor graph. In particular dimensions are absolute under elementary extension, and $d(x/c)\ge h$ is type-definable for fixed $c$ by adding the constant integer $d(c)$ to $h$.

\begin{lem}\label{alg}
In any admissible diagram let $d(c)=r$. Let $E_t(c,r)$ consist of all vertices and marked colors occurring in marked tests of value $r$ for $c$ with $v(R),|P|\le t$. Then $E_t(c,r)$ is finite and is defined by a formula over $c$ depending only on $t,r$ and the sorts. Moreover $\cl(c)=\bigcup_t E_t(c,r)$. In a model this implies $\cl(c)\subseteq\acl(c)$.
\end{lem}
\begin{proof}
Definability follows by listing the finitely many bounded patterns, with the required element distinguished. A minimizing marked test generates an actual minimizer and $k_P$ is exactly its chain count. The union assertion follows from Section 3 by including a path to any specified color in a minimizing diagram.

Take any finite family of these tests. Build a sequence of hulls by adjoining the diagrams generated by the tests, starting from one of them. Every hull and every intersection at a step is again a minimizer, by comparison over $c$. Maintain a set of finite paths certifying the actual count for the current hull. On adjoining a test, take the union of the two path sets. Each shared nonstandard chain contains a common mark, since the intersection is a minimizer and so must use that chain for a center or a coordinate of $c$. The standard chain has $0$ in common. No further paths are needed for this union. During forced closure each insertion has true increment zero by comparison and Section 2. An inserted center on an existing chain must make a square, since otherwise its cost is strictly negative. Its color is therefore adjacent to a mark already present. Inserting a center on a new chain also takes only one mark.

Skip tests whose generated diagrams are already contained. Each remaining step adds a vertex, since no unused chain can occur. If the last hull has $v$ vertices, at most $t(v+1)+v$ marks suffice to certify its cost $r$. By (G)
\[
                v^2< 3^{2r}\big(1+2v+t(v+1)\big)
\]
for $v>0$. This bounds the number of vertices in the union of any finite family, hence in the union of all the tests. Each color occurring in any original test is within $t$ successor steps of $0$, a color of $c$, or the color of one of these finitely many centers, since its finite component must be the unique component on that chain. This proves finiteness for colors as well.
\end{proof}

\begin{prp}[Lifting]\label{lifting}
Let $K=\cl(c)$ in a model $N$ of $T$, with $c$ finite. Let $D$ be a finite-dimensional admissible extension of $K$ with $K$ $d$-closed in $D$. There is an embedding of $D$ over $K$ into an elementary extension of $N$ with $d$-closed image.
\end{prp}
The dimension of $K$ and each of its tuples is intrinsic by Section 7. We first realize finitely many extra vertices and chains. We will use the finite sets in Lemma~\ref{alg} to obtain the full assertion by compactness.

\Needspace{7\baselineskip}\pdfbookmark[1]{10. Attaching one finite difference}{IIIsec10}
\head{10. Attaching one finite difference}
First take finite weak $W\subseteq D$ containing $c$, $A=W\cap K$. By Lemma~\ref{trace}, $A\st W$ and $WK$ is free over $A$. The trace $A$ is weak also in $N$, since it has cost $d(c)$ and is closed in $K$ and hence in $N$. We realize $WK$ itself as a $d$-closed diagram, preserving the dimension of $W$. The finite diagram $W$ can have further zero extensions in $D$ which will be dealt with in Section 11.

Work in an ultrapower of $M$ containing the original model elementarily (or use an ultraproduct with the elementary diagram). Represent a list of all vertices and one representative per chain of $A$ by tuples in $M$. Take finite strong stages $P_i$ in the copies of $M$ containing these representatives, with generated copies $A_i$ graph-closed there by first-order transfer. We use statements holding on a set in the ultrafilter throughout. We may take the stages to contain representatives of any fixed finite part of the original model, simultaneously in the limit, by indexing also by finite subsets. Explicitly use finite fragments of the elementary diagram and require the stage to contain all named elements of the fragment. Each fragment is realized in $M$ and we take an ultrafilter containing the cones of fragments. Thus $\prod P_i$ inside the ultrapower contains the original model and is graph-closed there. Here and below products in this argument are ultraproducts.

Attach the graph difference of $W$ to $P_i$ freely over $A_i$, transporting colors in chains of $A$ by their specified displacements and taking all other chains of $W$ fresh, with the original relative positions. Write $W_i$ for the transported piece. The graph conditions on $W_i$ persist (in particular condition 3 depends only on the graph), and $A_i\st W_i$. Indeed the graph is unchanged and increments over the base count exactly the same new chains, even if distinct base chains have coalesced far away. Thus Section 5 gives the graph conditions on $G_i=P_i W_i$ and $P_i\st G_i$, pending growth.

\subhead{Why a failure of growth is bounded}
Let $R$ be a closed graph test in $G_i$ leaving $P_i$. Its increment over its trace on $P_i$ is at least one, both with actual chains and with finite colors as in Section 5. For empty trace this uses $\delta(\varnothing)=0$. Thus positivity holds. A failure of (G) has fewer than $3v(W)$ vertices, since otherwise the trace has at least a third of them. The number of colors in a failing test is also bounded by (G) and positivity. If $W$ has no graph vertices there is no such failure.

\subhead{Passing a bounded test to the limit}
Suppose such failures occurred. Pass their bounded graphs and finite color sets to the ultraproduct. Write $P^*$ for the product of the stages and $G^*=P^* W$. Fresh chains remain disjoint from $P^*$. Extra bare chains in the product can be discarded along with any test colors there, since that only decreases the right side of (G). The limit test $R$ with color set $F$ is still closed and fails (G), since the finite successor graph on $F$ is unchanged. Set $R_0=R\cap P^*$, $R_1=R\cap W$ and $R_A=R\cap A$ on graph vertices.

The trace $R_0$ is closed in the product of the stages, hence even in the ambient ultrapower of $M$. Similarly $R_1$ is closed in $W$. The graph increment from $R_1$ to $R$ is $g(R_0)-g(R_A)$, and the color increment from $F\cap I(W)$ counts at least all chains of $R_0$ outside $A$. Indeed the only shared chains of $W,P^*$ are those of $A$. Consequently
\[
 g(R)+k_F\ \ge\ g(R_1)+k_{F\cap I(W)}
                 +\delta(A R_0)-\delta(A)
                 +2e_{\rm cross}-s_{\rm cross}.
\]
Here the last two counts refer to $A,R_0$ and are zero together or have positive net cost, by Section 3. In particular the gain is at least $\delta(\hull{A R_0})-\delta(A)\ge0$, since $A$ is weak in the ambient model. With gain at least one, (G) follows from $R_1$ if $R_1$ contains at least a third of the vertices. If it does not, the trace on $P_i$ already gives (G), since $v(R_0)+v(R_1)\ge v(R)$ and the vertex counts are constant on a set in the ultrafilter. We conclude $R_0\subseteq\cl(A)=K$, where we use Lemma~\ref{alg} to exclude new elements in an elementary extension.

Now $R$ lies in $KW$, where it is closed. Drop any spare colors in chains outside this union. This can only decrease the right side of (G). The union $KW$ is admissible by Lemma~\ref{trace}, a contradiction. Thus $G_i\in\K$. Embed it strongly into $M$ over $P_i$ using genericity, keeping the old representatives fixed.

\Needspace{7\baselineskip}\pdfbookmark[1]{11. No additional zero extensions}{IIIsec11}
\head{11. No additional zero extensions}
In the resulting ultrapower $W$ is closed. Consider a finite closed $U\supseteq W$ there and its trace $U_0$ in $\prod G_i$. This trace is closed. If $U$ leaves the product then $\delta(U/U_0)\ge1$. Indeed use finite representatives of the chains of $U$ and intersect the represented tests with $G_i$. Membership of each marked vertex and color in the stages agrees on a set in the ultrafilter. Strength of $G_i$ and comparison give at least one there. In detail, enumerate the graph and choose one representative per chain of $U$, specifying the finite shifts locating its center colors. In a factor the intersection retains exactly the marked vertices and representatives lying in $G_i$ and all chains they generate. Any merger between two representatives in that factor stays entirely on one side of membership in $G_i$. Outside chains can split in the limit, but the number outside cannot decrease, since every fixed finite chain equality in the limit holds in almost all factors. The graph increment is unchanged. This proves the assertion, including departures by a spare chain.

The product has graph precisely $P^* W$ since the new graph part has fixed finite size. It may have additional bare chains from unbounded displacements. After dropping any such spare chains in $U_0$ we have
\[
            \delta(U_0/W)=\delta((U_0\cap P^*)/A)
\]
for the reduced trace, by free gluing. Its right side is nonnegative, with equality only inside $K$ on the old side. Hence $W$ is weak and its closure is exactly $KW$, since the reverse inclusion follows from $c\subseteq W$. The embedding of $KW$ preserves its internal dimensions. To see this directly, every $d$-closed subdiagram computes its own dimensions, by intersecting a test with a finite weak part containing its trace. In $KW$ the sets $WA'$ for finite weak $A'\subseteq K$ of full base dimension containing $A$ are closed and have value $\delta(W)$, so exhaust it by weak parts. For subsets of $W$ the dimensions are also the original ones in $D$ by weakness of $W$ there. We have not required $KW$ to be graph-closed in $D$.

\subhead{Lifting all of $D$ by first-order bounds}
Fix a finite weak $W_0$ of $D$ containing $c$ and a tuple generating $D$ up to dimension closure. Let $b$ list its vertices and one representative of each chain, including $c$. Write $r=d_D(b)=\delta(W_0)$. Work with the elementary diagram of $N$ and constants for $D$ identified on $K$. Impose the following requirements.
\begin{enumerate}
\item The full atomic and negated atomic diagram of $D$, and graph closedness for each finite weak $W\supseteq W_0$ of $D$.
\item $d(b)\ge r$, a partial type by Section 9.
\item For each $t$, in each sort, require
\[
       \forall z\,\left(E_t(b,r)(z)\ \longrightarrow\
                       \bigvee_{e\in E^{D}_{\,t+H(t)}(b,r)} z=e\right).
\]
Only elements of the appropriate sort occur on the right. The disjunction is finite by Lemma~\ref{alg}. An empty disjunction denotes falsity.
\end{enumerate}

For a finite fragment choose a finite weak $W\subseteq D$ containing $W_0$, all indicated finite pieces and all mentioned constants from $D$. Such a choice exists by the directed union description. Realize $KW$ as above. Each specified weak subpiece stays weak by transitivity, since $W$ is weak in this realization. This gives the first two requirements.

For the third, take a marked test of value $r$ for $b$ with both sizes at most $t$. Its generated diagram has cost at least $r$ and at most $r$, so it lies in $\cl(b)\subseteq\cl(W)=KW$. Pull it back to $D$. Its graph is closed in $KW$, but may need further vertices in $D$. An exterior vertex still in $KW$ sees at most one in the test. A vertex outside $KW$ sees at most two, one from each of the closed sets $W,K$ in $D$. Apply Section 2. Taking the ambient hull gives at most $H(t)$ vertices, needs at most $H(t)$ extra marks and cannot increase the marked value. Since $d_D(b)=r$, the value remains $r$. Therefore every original mark and vertex lies in $E_{t+H(t)}^{D}(b,r)$. This verifies the finite fragment.

By compactness we obtain the required model. The copy of $W_0$ is closed, so $d(b)=r$. Every finite weak piece of $D$ containing $W_0$ has value $r$ and remains closed. Their union $D$ is contained in $\cl(b)$. Requirement 3 and Lemma~\ref{alg} give the reverse inclusion. This proves Proposition~\ref{lifting}. \hfill$\square$

\subhead{Types}
We emphasize that Lemma~\ref{alg} and Proposition~\ref{lifting} do not assume homogeneity of saturated models for the diagram language beyond elementary maps. The first uses a bound on explicit finite tests and the second uses only finite strong extension in $M$, followed by the two transfer arguments.

Isomorphisms between finite-dimensional $d$-closed subdiagrams in models are elementary. For an extra tuple on either side take dimension closure together with the old diagram and apply lifting on the other side, allowing elementary extensions. Induction on quantifier depth gives the claim. In a sufficiently saturated model these extensions can be realized inside the model. Lemma~\ref{alg} ensures that no new elements of the closure are introduced by this move. In particular any isomorphism on closures carrying marked tuples to each other preserves their complete types. Conversely conjugacy carries closures to closures.

The free union of two copies of a finite-dimensional $d$-closed extension over its $d$-closed base embeds with $d$-closed image by Sections 8--11, and similarly for arbitrarily many finite copies. This also proves the converse of Lemma~\ref{alg}, so $\cl=\acl$ on the real sorts.

\Needspace{7\baselineskip}\pdfbookmark[1]{12. Independence}{IIIsec12}
\head{12. Independence}
Put $d(a/C)=\min_{c\subseteq_{\rm fin}C}d(a/c)$ for finite tuples and
\[
                 a\ind_C B\quad\Longleftrightarrow\quad d(a/CB)=d(a/C).
\]
Use finite character on the left. Submodularity gives monotonicity of conditional dimension. Taking common finite witnesses gives additivity $d(ab/C)=d(a/C)+d(b/Ca)$. Hence invariance, symmetry, transitivity, both monotonicities and finite local character hold. Over fixed parameters the lower bounds on conditional dimension used below are partial types. For finite parameters $c$, the condition is just $d(xc)\ge d(c)+h$ for a fixed integer $h$, treated in Section 9.

For finite tuples and finite base use the two-piece assertion of Section 8 on their closures, and lifting over the prescribed side, to get independent extension. Types are preserved by Section 11. For arbitrary bases, require the given type and the lower bounds over each finite part of the base and the added parameters. A finite fragment is realized by taking a finite part of the base containing its parameters and attaining the minimum. Compactness gives extension.

For independence amalgamation over $K=\cl(c)$ with $c$ finite, let $a\equiv_K a'$, $a\ind_K b$, $a'\ind_K e$ and $b\ind_K e$. Identify the closures of $Ka$ and $Ka'$ over $K$ by conjugacy. Take the three faces
\[
          \cl(Kab),\qquad \cl(Ka'e),\qquad \cl(Kbe)
\]
with just the prescribed overlaps. Section 8 gives the independent total dimension and the faces are $d$-closed. Lift over the last face. The new tuple has both required types by Section 11 and is independent from $be$ over $K$. For a model base choose finite parameters in the model attaining the dimensions of all the tuples and pairs in the hypotheses, including the parameters of a finite fragment of the desired types. Their closure is contained in the model. Apply the finite-dimensional result there and use compactness with the conditional dimension bounds.

The arguments were given for finite tuples. For a small tuple on the left, take finitely many coordinates at a time. A finite fragment of the requirements on several subtuples is implied by realizing the prescribed types on their union independently, by monotonicity. These requirements are partial types by Section 9, so compactness applies. By the Kim--Pillay criterion \cite[Theorem 4.2]{KP} the theory is simple and this is nonforking. Every forking step lowers dimension, so it is supersimple of finite rank. Singleton dimensions are at most four (an index has dimension at most one). Imaginaries give the same bound on the ranks of real tuples over real sets by choosing representatives independently over the imaginary parameters.

\Needspace{7\baselineskip}\pdfbookmark[1]{13. Two transitions and a limit}{IIIsec13}
\head{13. Two transitions and a limit}
For each standard $i\ge0$ let $p_i$ be the type of $x\in X,y\in Y$ with dimension closure consisting of the pair, one common center of color $S^i0$ and the standard chain. For $q_i$ take two centers of colors $S^i0,S^{i+1}0$, both common. These finite diagrams occur strongly, and the types are well-defined by Section 11. The respective costs are
\[
                   9-4=5,\qquad 12-8+1=5 .
\]

Take arbitrary finite sets of points of the two sorts, all incident with a single center of color $S^i0$. On any chosen bipartite graph on the points add a separate center of color $S^{i+1}0$ incident with just the endpoints of each edge. The graph is 2-degenerate and all squares have the required form. A closed graph part containing the main center has value $3+t$ with $t$ chosen points. Indeed a secondary center occurs exactly when both its endpoints occur. Without the main center at most one point can occur and a part with $u$ secondary centers has at least $u+3$ units of cost if it has a point, otherwise $3u$. These bounds give (G) directly, using $v\le1+t+t^2/4$ in the first case.

In a strong copy each point is strong. The closure of a cross pair contains the main center and exactly its prescribed secondary center if present, and is strong by the same counts. This realizes $p_i,q_i$ according to an arbitrary graph. Reversing the two colors on the centers gives $p_{i+1},q_i$. A formula distinguishing consecutive types orients an arbitrary bipartite graph or its complement, so it has IP. In particular any stable formula must agree on each consecutive pair, and hence on all the $p_i$. All the $p_i$ are distinct, since the unique center's color can be tested against a specified iterate of $0$.

\subhead{The limit}
In a nonprincipal ultrapower of copies realizing $p_i$, the color of the common center is on a new chain. The displayed three-vertex diagram with this chain is still strong. A finite closed countertest adding a graph vertex would transfer with no greater relative increment to the factors, as in Section 11. A countertest adding only bare chains is impossible. In particular one must compare the \emph{relative} increments, since the value of the base itself has jumped. Its value is now $9-4+1=6$. It is the closure of the pair since the center is forced. Thus the limit pair is independent. For clarity, if the relative increment in the ultrapower were nonpositive, enumerate the finitely many graph vertices in the proposed closed extension, together with one representative of each chain and the finitely many displacements needed to its center colors. Closedness of this graph transfers. No represented base chain can split in the factors, since a fixed successor displacement transfers. Chains new over the base may merge with one another or with the base. The number of new chains in the factors is therefore no larger, and the graph increment is identical. This contradicts strength in the factors. All nonprincipal limits have the same type by Section 11, proving convergence.

\subhead{The exact ranks}
In any of the strong configurations for $p_i,q_i$, write $l$ for the main center. We have
\[
               d(x)=3,\quad d(x/y)=2,\quad d(x/yl)=1.
\]
Indeed the point and the incident point-center pair are strong there. In a square the only proper closed enlargement of the incident pair is the whole square, of cost five against four. Naming $x$ gives the final drop to zero. Thus $\SU(x)=3$ and $\SU(x/y)=2$ since each dimension drop forks and dimension is an upper bound. The same holds for $y$, giving joint rank five. The single-point closures at the limit are unchanged (or use convergence of the fixed marginal types). The independent limit has joint rank six.

Any parameter-free stable formula holding of a pair in $p_0$ holds of the independent limit, by the transitions and convergence. Its instance therefore cannot fork over the empty set, since the two columns have the same type. In fact a witnessing formula, being false at the limit, must differ on some consecutive pair, hence has IP. This proves the assertion over the empty set.

\subhead{An ordinary failure over one parameter}
In every grid add a distinct leaf center $b_y$ of color $0$ at each $y$-point. The graph conditions persist. On a closed test its trace in the old graph is closed and each included leaf adds either one or three. This gives (G), even for a test consisting entirely of leaves. Each former strong pair diagram enlarged by its column leaf $b=b_y$ is strong. Indeed every closed enlargement adds to the old trace or adds a leaf, and $b$ already costs just one. The leaf alone and the pair $yb$ are strong as well, by the same counts.

Write $p_i^+,q_i^+$ for the resulting triple types, with column $(y,b)$. At $p_0^+$ we have $d(b)=3$, $d(yb)=4$, $d(xyb)=6$ and $d(xb)=6$. For the last assertion, in the strong diagram any closed set containing $xb$ either omits $y$ and the main center, or contains both. Thus $x\ind b$, $\SU(x/b)=3$, $\SU(y/b)=1$, and $x$ forks with $y$ over $b$.

Every stable formula with the full column varying agrees on all these triples. Their $p_i^+$ limit again has strong displayed diagram by the relative test argument, now of value seven. Thus $x\ind yb$ there and $yb$ has its unchanged type. Transporting this independent instance rules out any ordinary witness, as claimed. Again any witness with all parameters varying has IP. This proves Theorem~\ref{sqthm}. \hfill$\square$

\division{IV}{From witnesses to the global statements}{conclusion}
\pdfbookmark[1]{1. Passing to the relation}{IVsec1}
\head{1. Passing to the relation}

We give the transfer argument explicitly because the placement of $C$ affects two of the four questions. The indiscernibility argument is the one in \cite[Remark 7.5]{BFM}, see also the proof after \cite[Lemma 4.5]{FM}.

\begin{prp}\label{transfer}
In an indiscernible configuration with forking in one direction and independence in the other, no pair on the forking side admits a stable witness of the corresponding kind. For a varying base, even a single forking-side pair with $r(a_i/C_jb_j)\le1$ is impossible.
\end{prp}
\begin{proof}
In the varying-base case suppose that $\varphi(a_i;b_j,c_j^*)$ holds for $i>j$, where $c_j^*$ is a finite subtuple of the enumeration of $C_j$, and that $\varphi(x;b_j,c_j^*)$ forks over $C_j$. Take the same coordinates $c_k^*$ from every $c_k$. Indiscernibility gives the formula on every pair of the same orientation. By invariance all the instances at $(b_k,c_k^*)$ fork over $C_k$. They are therefore false on every pair in the opposite direction. This gives the order property for $\varphi(x;y,z)$. By Theorem~\ref{rankone}, conditional rank at most one on the forking side would yield just such an ordinary stable witness. For the fixed-base version use indiscernibility over $C$ and leave the tuple of base parameters fixed throughout.
\end{proof}

There is a useful converse on fixed marginal types over a finite base in a countably categorical theory. If the fixed-base relation is stable there, a finite union of pair orbits defines it there, and after restriction to the marginal orbits this definition is a stable formula. This is the argument in Part I, Section 3, compare \cite[Corollary 4.4 and its proof]{PW} and \cite[Remark 7.6]{BFM}. No uniform definability assertion over an infinite base is needed.

\subhead{Realizing an indiscernible pattern}
For the converse obstructions we use two \emph{fixed complete types} of a row and an entire column, realized according to every finite bipartite graph. Specify the first type at $(i,j)$ for $i>j$ and the second for $i\le j$. Every finite fragment is realized by the grid construction. Compactness, followed by Ramsey's theorem and compactness, gives an indiscernible sequence with these two off-diagonal types. Both directions keep the original ranks and forking decisions because the pair types include the base on the column side when it varies. This avoids any assumption that rank or forking is definable. In contrast, the consecutive pairs of types in Part III both fork. They give no such obstruction to the global statement at $(3,3)$.

\Needspace{7\baselineskip}\pdfbookmark[1]{2. Proof of the classification}{IVsec2}
\head{2. Proof of Theorem~\ref{main}}
\begin{proof}
We treat positive ranks. If one tuple is algebraic over the base there is no forking.

\emph{Based witnesses.} Theorem~\ref{rankone} and fixed-base transposition give all pairs with $\min(m,n)\le2$. In the countably categorical case, Part I, Section 3 reduces the base to a finite one. At $(3,3)$ the forking and independent joint ranks are respectively less than six and equal to six. Theorem~\ref{switch} and the orbit argument therefore give a based stable witness. Theorem~\ref{cats} rules out $(3,4)$ and, by transposition of its empty-base grid, $(4,3)$. Theorem~\ref{sqthm} rules out $(3,3)$ in the general class. Here the separation from a \emph{single} independent limit type is enough. An instance at one column which forks cannot be true of an independent pair with a conjugate column.

\emph{Ordinary witnesses.} If $m\le2$, forking forces $r(a/Cb)\le1$ and Theorem~\ref{rankone} applies. Theorem~\ref{cats} gives the obstruction at $(3,1)$ in both classes. The last construction in Part III proves the same obstruction independently for the general class.

\emph{The fixed-base relation.} For a marginal rank at most two use Proposition~\ref{transfer} and the based result. At $(3,3)$ apply Theorem~\ref{switch} directly, with no categoricity assumption and no reduction of $C$. Opposite forking decisions would force different joint ranks. The two complete types in Part II, Section 15 give actual switches at $(3,4)$ and $(4,3)$ over the empty set by the preceding indiscernibility argument.

\emph{The varying-base relation.} Proposition~\ref{transfer} excludes every switch with $m\le2$. With the notation of Part II, Section 15, choose the column $(b_j,M_{b_j})$ and set $C_j=\{M_{b_j}\}$. In both directions the marginal ranks over $C_j$ are $3,1$, whereas the conditional rank of $a_i$ over $C_j b_j$ is two on an edge and three on a nonedge. Hence the grid gives a switch at $(3,1)$.

Finally, the independent pure-sort coordinates of Part I, Section 3 raise either rank by any prescribed nonnegative integer. For the global examples they can be held constant throughout the indiscernible sequence. For the local limit example the same coordinates are used at every finite step and in the limit. Thus every omitted pair fails in the stated class. A theory required to be non-countably-categorical can also be obtained from either categorical example by adding a disjoint infinite pure sort with countably many distinct named elements. Such a sort is strongly minimal, and the named elements already give infinitely many one-types.
\end{proof}

\Needspace{7\baselineskip}\pdfbookmark[1]{3. Parameters and earlier examples}{IVsec3}
\head{3. Parameters and earlier examples}
\subhead{One formula with two partitions}
Fix the edge triple $(a,b,M)$ in Part II, Section 15, where $M$ is the additional line at $b$. Let $\chi(x,y,z)$ isolate its complete type over $\varnothing$. The calculation there gives
\[
               b\in\acl(aM)\setminus\acl(M),\qquad r(a/M)=3.
\]
Hence $\chi$ has uniformly finite $y$-fibers over $(x,z)$ by homogeneity of the pair orbit. As a formula in $y;(x,z)$ it is stable and its instance at $(a,M)$ forks over $M$. As a formula in $(x,z);y$ it is stable by transposition, and fixing $z=M$ still gives stability in $x;y$. But in $x;(y,z)$ it has IP, since it distinguishes the two triple types on all grids. Every formula witnessing $a\dep_M b$ in the latter partition must make the same distinction. This explains the qualification concerning \cite[Theorem 3.6 and Proposition 3.12]{BH} in the introduction.

\subhead{A rank predicate can itself order a sequence}
In the varying-base question the ranks specify which pairs are being compared. Consider instead the invariant relation
\[
      R_{m,n}(x;y,z)\ \Longleftrightarrow\
       r(x/z)=m,\quad r(y/z)=n,\quad x\dep_z y .
\]
This relation can have IP already for $m=n=2$. In the original grid of Part II take the row $a$, the column point $b$ and the common line $\ell$, with $z=b$ and $y=\ell$. We have
\[
 r(a/b)=
 \begin{cases}2&\text{on edges},\\3&\text{on nonedges},\end{cases}
 \qquad r(a/b\ell)=1,\qquad r(\ell/b)=2.
\]
Indeed $b\ell$ and $ab\ell$ are strong of values six and seven, so the first conditional rank over $b\ell$ is one. The dimension bound gives $r(\ell/b)\le2$. A nonedge gives $r(a/b)=3$, whence $r(\ell/b)\ge2$ by additivity. All incident $b,\ell$ in these grids have the same marked closure, so this also holds on edges. Thus $R_{2,2}(a;\ell,b)$ codes the graph although $a$ forks with $\ell$ over $b$ on \emph{both} sides. The apparent order comes entirely from the rank test.

\subhead{What follows already from the rank-101 example}
For clarity we separate a consequence of the earlier construction from its stated results. This paragraph uses the notation and results of \cite{AI} only and is independent of our proof. Start with the finite grid of \cite[Lemma 7.1]{AI}. For each column $b$ freely attach a new line $M_b$ at $b$ alone. This is an iterated strong amalgam by \cite[Proposition 4.7]{AI}, since a point is strong in a single incident point-line pair. Thus the grid embeds strongly with all its added lines. Put $M=M_b$. The dimension calculation, with the weights of \cite[\S2.2]{AI}, is
\[
\begin{array}{c|rrrr}
 &d(M)&d(bM)&d(aM)&d(abM)\\ \hline
 \text{edge}&200&201&301&301\\
 \text{nonedge}&200&201&301&302 .
\end{array}
\]
Indeed an added line costs $100$ with its column and $200$ without it. The trace on the original grid is closed. The minimum for $abM$ is therefore attained by adjoining $M$ to the old closure of $ab$, of cost $201$ or $202$. For $aM$, omitting $b$ gives a minimum of $101+200$, and including it gives at least $201+100$. The same calculation with just $M$ or $bM$ gives the first two entries. The old closure of $ab$ together with $M$ is strong, since its trace is strong and $M$ already costs the minimum. The marked strong diagrams determine the types by \cite[Theorem 5.5]{AI}, and dimension equals rank by \cite[Theorem 6.7]{AI}. Thus the argument of Part II, Section 15, applied to that paper's structure gives ordinary and varying-base failure at $(101,1)$. This last inference uses the extra lines and is not stated in that paper. The empty-base case $(101,101)$ follows directly from \cite[Proposition 7.2 and Remark 7.3]{AI}.

\subhead{Methodology}
Scott Mutchnik posed the rank questions and suggested comparing the local and global classifications. ChatGPT 6.3 Astra generated the results, proofs and manuscript text. The process included AI-assisted literature searches, checks of the arguments and exploratory enumeration of small diagrams in C++. The proofs do not depend on the computations and have not been formally verified.

\clearpage
\renewcommand{\partnamehere}{References}
\pdfbookmark[0]{References}{refs}
\end{document}